\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\N}{\mathcal N}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\scdens}{\rho_{\mathrm{sc}}}
\newcommand{\scdf}{F_{\mathrm{sc}}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\atanh}{arctanh}
\DeclareMathOperator{\arcosh}{arcosh}

\DeclareMathOperator{\tr}{tr}
\hypersetup{pdftitle={Sharp support order for the unrestricted Gaussian mixture NPMLE: Every fixed dimension and the semicircle law on the line},
  pdfauthor={Sayed Barez},pdfsubject={Nonparametric maximum likelihood and finite Gaussian mixture approximation}}

\title{Sharp support order for the unrestricted Gaussian mixture NPMLE\\[2pt]
\large Every fixed dimension and the semicircle law on the line}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
For every fixed dimension $d$, we prove that the unrestricted Gaussian location mixture nonparametric maximum likelihood estimator has $O((\log n)^d)$ support points, uniformly over mixing laws with a fixed subgaussian moment bound. The bound holds simultaneously for the union of all maximizers' supports with failure probability $O(n^{-A})$ for arbitrary fixed $A>0$, and is attained in order at every nondegenerate isotropic Gaussian mixing truth. In dimensions $d\ge2$ we prove a dimension-dependent strict excess over the total-degree Hermite rank lower bound, a limiting leverage-weighted spatial law, and a bound on every microscopic bulk hole. These give a strict improvement on the rank-predicted exponent for finite Gaussian mixture approximation and on the dimension lower bound for positive Gaussian cubature. On the line, for mixing densities with subquadratic log-ratio to $\N(0,s)$, let $a=\atanh((1+2s)^{-1/2})$. The number of fitted atoms is asymptotic to $(\log n)/(4a)$ and their rescaled unweighted locations, including the full real contact set, obey the semicircle law. We determine typical atom weights and, under a bounded uniformly continuous density-ratio hypothesis with a positive lower bound, typical spacings. The optimal squared Hellinger error by $m$-point mixtures is $\exp(-4am+o(m))$, and every sequence attaining this exponent obeys the corresponding spatial and weight laws. The upper bound in arbitrary dimension uses localized data perturbations and a complex gradient zero count; the lower and geometric results use Hermite frames and the Fourier transform of the Euclidean ball.
\end{abstract}

\section{Introduction and main results}

Let $\varphi_d$ be the standard normal density on $\R^d$, and let $G$ be a probability law on $\R^d$. The Gaussian location mixture generated by $G$ has density
\[
  p_G^{\mathrm{obs}}(u)=\int_{\R^d}\varphi_d(u-v)\dd G(v).
\]
For independent observations $X_1,\ldots,X_n$ with density $p_{G_*}^{\mathrm{obs}}$, the unrestricted nonparametric maximum likelihood estimator (NPMLE) is any probability law $\widehat G$ maximizing $\sum_{i=1}^n\log p_G^{\mathrm{obs}}(X_i)$ over all probability laws on $\R^d$. Define the real contact set by
\begin{equation}\label{eq:contact-def}
  \mathcal C_n=\left\{u\in\R^d:\ \sum_{i=1}^n
   \frac{\varphi_d(X_i-u)}{p_{\widehat G}^{\mathrm{obs}}(X_i)}=n\right\}.
\end{equation}
It contains $\supp(\widehat G)$ by the likelihood optimality condition. The atoms and the contacts are counted as distinct locations throughout. Strict concavity in the vector of fitted sample densities gives the same contact function for all maximizers.

Polyanskiy and Wu \cite[Theorem 1 and Remark 1]{PW} established the logarithmic order of the support upper bound on the line for subgaussian truths and discussed its sharpness. Han, Shen and Wu \cite[Theorem 1.1]{HSW} proved support bounds of order $(\log n/\log\log n)^d$ for the estimator on a fixed $d$-dimensional cube, and identified the difficulty for unconstrained estimation in their Section~4. Han, Mart\'{i}nez Le\'{o}n and Qian \cite{HMQ} developed local Hellinger adaptation for Gaussian and Poisson mixtures. For finite-mixture approximation, Ma, Wu and Yang \cite{MWY} obtained bounds within constant factors for the minimum order needed to reach a prescribed accuracy in several divergences. Blanchi \cite{Blanchi} gives Gaussian-truth approximation asymptotics on the line, including a leading prefactor for squared Hellinger distance. We establish the sharp support order in every fixed dimension, further geometric conclusions in dimensions at least two, and the exact support and local laws on the line.

\subsection{Sharp support order in every fixed dimension}

\begin{theorem}[All-dimensional support bound]\label{thm:dimension}
Fix $d\ge1$, $b_0>0$, $M_0<\infty$ and $A>0$. Suppose
\begin{equation}\label{eq:subgaussian}
 \int e^{b_0|u|^2}\dd G_*(u)\le M_0.
\end{equation}
There is $C=C(d,b_0,M_0,A)$ such that with probability $1-O(n^{-A})$, uniformly over this class,
\begin{equation}\label{eq:dim-upper}
 \#\bigcup_{\widehat G\text{ maximizing}}\supp(\widehat G)\le C(\log n)^d.
\end{equation}
The same upper bound holds for $\#\mathcal C_n$. At the Gaussian mixing truth $G_*=\N(0,sI_d)$ for fixed $s>0$, put $a=\atanh((1+2s)^{-1/2})$. Every maximizing mixing law has, with probability $1-O(n^{-A})$,
\begin{equation}\label{eq:dim-lower}
 \#\supp(\widehat G)\ge (1+\eta_d)\frac{1}{d!}\left(\frac{\log n}{4a}\right)^d
 \quad(d\ge2),
\end{equation}
where $\eta_d>0$ depends only on $d$. For $d=1$, the lower bound has factor $1-o(1)$ in place of $1+\eta_d$. In particular at every such Gaussian truth the support count is $\Theta((\log n)^d)$ simultaneously for all maximizing laws.
\end{theorem}

For the geometric conclusions at isotropic Gaussian truth, use
\begin{equation}\label{eq:gaussian-params}
 v=1+s,\quad w=\sqrt{1+2s},\quad c=\sqrt{w/(2v)},\quad
 e=\sqrt{v/(sw)},\quad k=\frac{\log n}{2a}.
\end{equation}
Here $z_i=eu_i$ are the rescaled atom locations, $\lambda_i$ their masses, and $\gamma_d$ is the density of $\N(0,(v/w)I_d)$. Let $\phi_\alpha(z)$ be the product of the normalized functions $2^{-1/4}h_{\alpha_j}(z_j/\sqrt2)$, where
\[
 h_j(y)=\pi^{-1/4}\operatorname{He}_j(\sqrt2y)e^{-y^2/2}/\sqrt{j!}.
\]
For $N=\lfloor k/2-\sqrt k\rfloor$, put $D_N=\binom{N+d-1}{d}$ and
\[
 K_N(z,y)=\sum_{|\alpha|<N}\phi_\alpha(z)\phi_\alpha(y),\qquad
 \ell_i=\frac{\lambda_i}{\gamma_d(z_i)}K_N(z_i,z_i).
\]
Write $B_d=\{\xi\in\R^d:|\xi|<1\}$ for the unit ball and $|B_d|$ for its volume. Define the finite positive number
\begin{equation}\label{eq:hole-constant}
 R_d^2=\inf_{f}\frac{\int_{B_d}|\nabla f|^2\dd\xi}{\int_{B_d}f^2\dd\xi},
\end{equation}
where $f(\xi)=\psi(|\xi|^2)\not\equiv0$ and $\psi$ is smooth and zero on a neighborhood of $[1,\infty)$.

\begin{theorem}[Gaussian frame geometry]\label{thm:geometry}
At isotropic Gaussian truth, for each fixed $A>0$ there are events of probability $1-O(n^{-A})$ on which, along every sequence of samples and maximizing laws,
\begin{equation}\label{eq:leverage}
 \frac1{D_N}\sum_i\ell_i\delta_{z_i/(2\sqrt N)}\ \Rightarrow\
 \rho_d(x)\dd x,\qquad
 \rho_d(x)=\frac{d!\,|B_d|}{\pi^d}(1-|x|^2)_+^{d/2}.
\end{equation}
For every $0<r<1$ the maximal bulk hole satisfies
\begin{equation}\label{eq:hole}
 \limsup_{n\to\infty}\sup_{|x|\le r}
 \sqrt{N(1-|x|^2)}\,\min_i|z_i-2\sqrt N x|\le R_d
 \le\sqrt{d(d+4)/2}.
\end{equation}
\end{theorem}

\begin{theorem}[Higher-dimensional approximation]\label{thm:approx-d}
Fix $s>0$ and $d\ge2$. Let $E_J$ be the infimum of squared Hellinger error between the output $\N(0,(1+s)I_d)$ and standard Gaussian convolutions of probability laws supported on at most $J$ points. For all sufficiently large $J$, $E_J\le\exp(-c_{s,d}J^{1/d})$ for a positive constant $c_{s,d}$. Moreover, with $\eta_d$ as in Theorem~\ref{thm:dimension},
\begin{equation}\label{eq:approx-d}
 \limsup_{J\to\infty}J^{-1/d}\log(1/E_J)
 \le 4a\left(\frac{d!}{1+\eta_d}\right)^{1/d}.
\end{equation}
In particular $\log(1/E_J)=\Theta(J^{1/d})$.
\end{theorem}

\begin{corollary}[Positive Gaussian cubature]\label{cor:cubature}
For each fixed $d\ge2$ there is $\eta_d>0$ such that every positive cubature formula for the standard Gaussian measure integrating polynomials through degree $2m$ has at least $(1+\eta_d)\binom{m+d}{d}$ distinct nodes for all sufficiently large $m$. The conclusion also holds for sequences of positive formulas integrating the square of every polynomial of degree at most $m$ with uniformly vanishing relative error.
\end{corollary}

\subsection{Exact results on the line}

For the following one-dimensional results set $d=1$, $\varphi=\varphi_1$. Fix $s>0$ and a nonnegative, locally bounded function $b$ on $\R$ with $b(u)=o(u^2)$ as $|u|\to\infty$. We assume that the true mixing law has density $g_*$ and
\begin{equation}\label{eq:class}
 \left|\log\frac{g_*(u)}{\varphi_s(u)}\right|\le b(u)
 \quad\text{for a.e. }u\in\R,
\end{equation}
where $\varphi_s$ is the density of $\N(0,s)$ (variance $s$). The parameters used throughout are
\begin{equation}\label{eq:params}
 \begin{gathered}
 v=1+s,\qquad w=\sqrt{1+2s},\qquad a=\atanh(1/w),\qquad C=\cosh a,\\
 e=\sqrt{\frac{v}{sw}},\qquad c=\sqrt{\frac{w}{2v}},\qquad
 k=\frac{\log n}{2a}.
 \end{gathered}
\end{equation}
The limiting distribution is the semicircle probability on $[-1,1]$, with density and distribution function
\[
 \scdens(x)=\frac{2}{\pi}\sqrt{(1-x^2)_+},\qquad
 \scdf(x)=\int_{-\infty}^x\scdens(t)\dd t.
\]
Write $z=eu$ for a mixing location in rescaled coordinates, and let $\gamma(z)$ denote the density of $\N(0,v/w)$. Thus $W(z)=g_*(z/e)/(e\gamma(z))$ is the density ratio of the rescaled mixing law to $\gamma(z)\dd z$.

\begin{theorem}[Semicircle law and exact support count]\label{thm:main}
Under \eqref{eq:class}, uniformly over the class with fixed $s,b$ and simultaneously for every unrestricted NPMLE, one has
\begin{equation}\label{eq:semicircle}
 \frac{2}{k}\sum_{u\in\supp(\widehat G)}\delta_{eu/\sqrt{2k}}
 \ \xrightarrow{\ \mathrm{weakly\ in\ probability}\ }\ \scdens(x)\dd x.
\end{equation}
The same convergence holds with $\supp(\widehat G)$ replaced by $\mathcal C_n$. In particular both cardinalities are asymptotic in probability to $(\log n)/(4a)$. For every continuous $f$ of at most polynomial growth, convergence of the integrals against these measures also holds in $L^p$ for each finite $p\ge1$, uniformly over the class.
\end{theorem}

\begin{theorem}[Typical spacings and weights]\label{thm:local}
Let $z_1<\cdots<z_M$ be the rescaled fitted locations, $x_i=z_i/\sqrt{2k}$ and $\lambda_i=\widehat G\{z_i/e\}$. Under \eqref{eq:class}, for every $\epsilon>0$,
\begin{equation}\label{eq:logweights}
 \frac{1}{M}\#\left\{i:\left|\frac{\log\lambda_i}{k}+\frac{w}{v}x_i^2\right|>\epsilon\right\}
 \xrightarrow{\ \Prob\ }0.
\end{equation}
If, in addition, $W$ is bounded, bounded away from zero and uniformly continuous, then
\begin{equation}\label{eq:spacing}
 \frac1M\sum_{i=1}^{M-1}\left|\frac{k}{2}\big(\scdf(x_{i+1})-\scdf(x_i)\big)-1\right|
 \xrightarrow{\ \Prob\ }0,
\end{equation}
and the typical atom weight is
\begin{equation}\label{eq:weights}
 \lambda_i=(1+o(1))\,\gamma(z_i)W(z_i)\,
 \frac{\pi\sqrt{2/k}}{\sqrt{1-x_i^2}}.
\end{equation}
More precisely, for each fixed positive relative tolerance, the fraction of indices violating \eqref{eq:weights} tends to zero in probability, counting $|x_i|\ge1$ as violations. All the assertions under \eqref{eq:class} are uniform for fixed $s,b$. The assertions involving $W$ are also uniform if its upper and positive lower bounds and modulus of continuity are fixed.
\end{theorem}

We use the squared Hellinger distance $\mathsf H^2(p,q)=\int(\sqrt p-\sqrt q)^2$. For $m\ge1$ define
\[
 d_m(G_*)=\inf_{\#\supp(G)\le m}\mathsf H^2(p_G^{\mathrm{obs}},p_{G_*}^{\mathrm{obs}}).
\]
\begin{theorem}[Optimal approximation and stability]\label{thm:approx}
For every truth satisfying \eqref{eq:class},
\begin{equation}\label{eq:approx}
 d_m(G_*)=\exp(-4am+o(m))\qquad(m\to\infty).
\end{equation}
Every sequence of probability laws $G_m$ supported on at most $m$ locations and satisfying
\begin{equation}\label{eq:rate}
 \mathsf H^2(p_{G_m}^{\mathrm{obs}},p_{G_*}^{\mathrm{obs}})\le\exp(-4am+o(m))
\end{equation}
has the support law \eqref{eq:semicircle} and the weight law \eqref{eq:logweights} deterministically, with $k=2m$ and $\widehat G=G_m$. Under the additional assumptions on $W$ in Theorem~\ref{thm:local}, it also has the spacing and weight laws \eqref{eq:spacing}--\eqref{eq:weights}.
\end{theorem}

\begin{corollary}[Finite Gaussian channel constellations]\label{cor:channel}
Let $G_m$ be supported on at most $m$ locations, and suppose its second moment is at most $s$. For the additive standard Gaussian channel let $I(G_m)$ denote mutual information in nats. If
\[
 \tfrac12\log(1+s)-I(G_m)\le\exp(-4am+o(m)),
\]
then the locations and weights obey all the conclusions of Theorems~\ref{thm:local} and \ref{thm:approx} with $G_*=\N(0,s)$, $W=1$ and $k=2m$.
\end{corollary}

For the all-dimensional upper bound, we perturb observations in small data cubes inside a central region. Two likelihood inequalities suppress the response of fitted sample denominators along a fixed polynomial-annihilating subspace. A sign-change argument gives full real rank for the variation of a tilted complex gradient, and a small-ball bound on slices controls the gradient minimum on a complex sphere. The zero-count proposition of Han, Shen and Wu then bounds every real contact simultaneously. Tensor Hermite moment tests give the matching support lower bound. In dimensions at least two, local kernels converge to the Fourier transform of a ball, and the geometry of its radial zeros forces a strict excess over the total-degree rank lower bound.

On the line a scalar logarithmic potential of the complex zeros identifies the exact support law. Hermite estimates give a global majorant that is harmonic in a slit ellipse. Truncating at the observation edge gives a second harmonic majorant on two exterior strips. Positive empirical fluctuations at intermediate real locations force equality with both harmonic functions. The limiting zero measure on the scaled real hull has mass one and density $\scdens$. The moment lower bound forces the real contacts and fitted atoms, each accounting for at least two complex zeros, to exhaust this mass. The local and deterministic results use further consequences of the moment tests.

\section{The support upper bound in arbitrary dimension}\label{sec:dim-upper}

We prove \eqref{eq:dim-upper} and the corresponding contact bound under \eqref{eq:subgaussian}. Throughout this section constants may depend on $d,b_0,M_0,A$. Write $t=\sqrt{\log n}$. The moment assumption and the Gaussian noise give a uniform exponential moment for $|X|^2$, so that all observations have norm at most $Bt$ except with probability $O(n^{-A})$, for a sufficiently large fixed $B$. Projection onto the data convex hull strictly improves each kernel factor at every observation for any location outside the hull. Hence every maximizer is supported there, existence follows by compactness, and every contact lies there.

\subsection{Conditional data cubes}

Choose a small fixed $\rho>0$ depending only on $d$. On $Q=[-\rho t,\rho t]^d$ the true observation density $p$ satisfies $p\ge n^{-1/2}$ for large $n$, by retaining at least half the mixing mass in a fixed ball. Its gradient is uniformly bounded by the supremum of the Gaussian gradient. Take $B>1+\rho\sqrt d$.

Let $K$ be a large constant and choose
\[
 E=K\sqrt{\log K},\quad H=K(\log K)^{3/4},\quad
 m=\lfloor\delta K\log n\rfloor,
\]
with $\delta>0$ sufficiently small depending only on $d,\rho$, specified below. Choose $K$ large first, then let $n$ grow. Factors $n^{O(1)}$ have exponents bounded independently of $K$, and factors $n^{O(K)}$ have exponents bounded by a constant times $K$. Fixed powers of $K$ and $\log n$ can be absorbed by increasing the exponent by one. The ratios $E/K$, $H/E$ and $K\log K/H$ tend to infinity as $K$ increases.

Condition on the set $I$ of observations in $Q$, all observations outside $Q$, and the cell containing each observation in $Q$ in an equal subdivision of mesh $h\in[n^{-E}/2,n^{-E}]$. Write $a_i$ for its center for $i\in I$. Good conditioning values are those with the outside observations in the ball of radius $Bt$ and with the centers forming a $t^{-20}$-net of $Q$. They have probability $1-O(n^{-A})$: require an observation in each coarser grid cell of side comparable to $t^{-20}/(4\sqrt d)$, then use the lower density bound and a union bound. Under good conditioning the free observations range over a cube of $N_c=d|I|$ real coordinates and side $h$. Their joint density relative to the uniform density on this cube is at most two, by $|\nabla\log p|=O(n^{1/2})$ and $nhn^{1/2}=o(1)$.

For a fit at dataset $X$ write
\[
 g(x)=\frac{p_G^{\mathrm{obs}}(x)}{\varphi_d(x)}=\int e^{u\cdot x-|u|^2/2}\dd G(u).
\]
The values of $g$ at the data are unique by strict concavity, and are continuous in the free coordinates by compactness of the laws supported on the common ball of radius $Bt$ and taking subsequences of maximizers at convergent datasets. Fix a fit $g_0$ at the centers. The notation $\cdot$ in complex expressions means the bilinear dot product, while $|\cdot|$ is Euclidean norm.

On the data ball, $g,1/g$ and their first two derivatives are bounded by $n^{O(1)}$ and $|\nabla\log g|\le Bt$. On $Q$ each such $g$ admits a polynomial approximation through two derivatives of degree at most $\lfloor m/3\rfloor$ with error $n^{-12H}$. Indeed expand $e^{u\cdot x}$ in its Taylor series. Since $|u\cdot x|\le B^2\log n$, the factorial remainder through two derivatives is bounded by
\[
 n^{O(1)}(C_B/(\delta K))^{\lfloor m/3\rfloor-2},
\]
which has the required size by the hierarchy above. If $g,f$ are two such fits and $D=\max_i|(g-f)(X_i)|$ at a dataset in the cube, then
\begin{equation}\label{eq:dim-polybound}
 \norm{g-f}_{C^2(Q)}\le n^{O(1)}(D+n^{-10H}).
\end{equation}
To verify this, approximate the difference by its polynomial. The univariate Markov inequality along coordinate lines bounds the derivative of a polynomial of degree $m$ by $O_d(m^2/(\rho t))$ times its supremum on $Q$. The moving data form a $2t^{-20}$-net, so the supremum is at most twice the maximum at these data points for large $n$. Apply Markov again to the derivatives, absorbing polynomial factors and approximation errors. A derivative estimate with $m^3$ in place of $m^2$ would suffice as well.

\subsection{Suppressing the denominator response}

For fits $g,f$ at $X,Y$ in the same conditional cube write $\Delta=g-f$ and $r=|X-Y|$ on moving coordinates. The likelihood inequalities toward the other fit give $\sum_i\Delta(X_i)/g(X_i)\ge0$ and $\sum_i\Delta(Y_i)/f(Y_i)\le0$. Consequently
\begin{equation}\label{eq:dim-opt}
 \sum_i\frac{\Delta(X_i)^2}{g(X_i)f(X_i)}
 \le\sum_{i\in I}\left[\frac{\Delta(X_i)}{f(X_i)}-\frac{\Delta(Y_i)}{f(Y_i)}\right].
\end{equation}
By \eqref{eq:dim-polybound}, the bounds for the denominators, and the mean value theorem, $D^2\le n^{O(1)}r(D+n^{-10H})$, hence
\begin{equation}\label{eq:dim-first}
 D\le n^{O(1)}(r+n^{-5H}).
\end{equation}
In particular each fit differs from the center fit in $C^2(Q)$ by at most $n^{-E+O(1)}$, using $r\le\sqrt{N_c}h$.

Let $V$ be the fixed real linear space of perturbations $v=(v_i)_{i\in I}$ satisfying
\begin{equation}\label{eq:dim-annihilator}
 \sum_{i\in I} v_i\,P(a_i)/g_0(a_i)^2=0\quad\text{in }\R^d
 \quad(\deg P\le m).
\end{equation}
For $X-Y\in V$ we improve \eqref{eq:dim-first} to
\begin{equation}\label{eq:dim-second}
 D\le n^{O(1)}(n^{-E}r+n^{-4H}).
\end{equation}
Indeed integrate the gradient of $\Delta/f$ along each segment in \eqref{eq:dim-opt}. Its numerator $L=f\nabla\Delta-\Delta\nabla f$ has $C^1(Q)$ norm at most $n^{O(1)}(D+n^{-10H})$ by \eqref{eq:dim-polybound}. Replacing $L$ on each segment by $L(a_i)$ and its denominator by $g_0(a_i)^2$ costs at most $n^{-E+O(1)}(D+n^{-10H})$ per gradient, by \eqref{eq:dim-first}. The polynomial approximations for $g,f$ and their derivatives show that $L(a_i)$ is a vector polynomial of degree at most $m$ up to error $n^{-11H}$. Equation \eqref{eq:dim-annihilator} cancels that polynomial part. Thus $D^2\le n^{O(1)}r(n^{-E}D+n^{-9H})$, which implies \eqref{eq:dim-second} since $r\le1$ for large $n$.

\subsection{The tilted likelihood gradient}

Fix $\omega=(1,0,\ldots,0)$. For the fit $g$ at $X$ define the entire function
\[
 F_X(z)=e^{\omega\cdot z}\left(1-e^{-z\cdot z/2}\frac1n\sum_i\frac{e^{z\cdot X_i}}{g(X_i)}\right).
\]
The bracket is nonnegative on the real domain by the likelihood optimality condition, so every real contact is a zero of $\nabla F_X$. Write
\begin{equation}\label{eq:tilt}
 \begin{aligned}
 T_X(z)&=e^{z\cdot z/2-\omega\cdot z}\nabla F_X(z)\\
 &=\omega e^{z\cdot z/2}-\frac1n\sum_i \frac{U_z(X_i)}{g(X_i)},
 & U_z(x)&=e^{z\cdot x}(x-z+\omega).
 \end{aligned}
\end{equation}
For $|z|\le Kt+1$, $|x|\le Bt$, the functions $U_z$ and their derivatives through order two in $z,x$ are bounded by $n^{O(K)}$. For each $z$ on $|z|=Kt$ define the real-linear map to $\C^d=\R^{2d}$
\[
 Jv=-\frac1n\sum_{i\in I}\partial_{v_i}(U_z/g_0)(a_i).
\]
For $X-Y\in V$,
\begin{equation}\label{eq:tilt-linear}
 |T_X(z)-T_Y(z)-J(X-Y)|\le n^{O(K)}(n^{-E}r+n^{-4H}).
\end{equation}
First replace $g$ by $f$ at all the $X$ observations using \eqref{eq:dim-second}. Only moving coordinates remain in the difference of the sums. Along their segments replace the derivatives of $U_z/f$ by those of $U_z/g_0$ at their centers, using \eqref{eq:dim-first}, \eqref{eq:dim-polybound} and the derivative bounds. This proves the estimate.

\subsection{Full real rank from sign changes}

Write $z=\alpha+i\beta$, with $|z|=Kt$ and $|\beta|\ge Kt/2$. We show that every real unit functional on $\C^d$ has composition with $J|_V$ of norm at least $n^{-O(K)}$. Represent the functional as $y\mapsto\Re(u\cdot y)$ with complex $|u|=1$. Its composition with $J$ is represented by $-1/n$ times the list of gradients of $\Re(u\cdot U_z/g_0)$ at the centers. By \eqref{eq:dim-annihilator}, $V^\perp$ consists of lists of vector polynomials of degree at most $m$ evaluated at the centers and divided by $g_0(a_i)^2$. Suppose its projection to $V$ has norm below $n^{-C_0 K}$ with $C_0$ sufficiently large. Project the list onto $V^\perp$, take its component along $b_1=\beta/|\beta|$ and multiply by $-ng_0(a_i)^2$. One obtains a real polynomial $P$ of degree at most $m$ with
\begin{equation}\label{eq:osc-fit}
 |P(a_i)/W_0(a_i)-S(a_i)|\le n^{-1}\quad(i\in I),
\end{equation}
where $W_0(x)=e^{\alpha\cdot x}g_0(x)>0$, $W_0,1/W_0\le n^{O(K)}$ on $Q$, and differentiation gives
\[
 \begin{aligned}
 S(x)&=\Re\{e^{i\beta\cdot x}[(b_1\cdot z-\partial_{b_1}\log g_0(x))L(x)+u\cdot b_1]\},\\
 L(x)&=u\cdot(x-z+\omega).
 \end{aligned}
\]
In fact \eqref{eq:osc-fit} gives $|P/W_0-S|=o(1)$ uniformly on $[-3\rho t/4,3\rho t/4]^d$. To see this, $|S|=O_K(t^2)$, $|\nabla S|=O_K(t^3)$ since $\nabla^2\log g_0$ is a covariance under a law supported on the data ball. In a cube of side $t^{-1}$ centered at any test point in the inner region, $W_0$ is comparable to its center value by $|\nabla\log W_0|\le(K+B)t$. The centers inside this small cube form an $O_d(t^{-20})$-net, by first moving boundary points slightly inward. The polynomial derivative estimate gives $\sup|\nabla P|\le O_K(t^7)\sup|P|$ on this cube. Applying \eqref{eq:osc-fit} at its net bounds $\sup|P|$ by $O_K(t^2)$ times the center value of $W_0$, hence $\sup|\nabla(P/W_0)|=O_K(t^9)$. Use the nearest center to deduce the asserted error.

Choose $j$ with $|u_j|\ge1/\sqrt d$. One of $x_0=\pm(\rho t/2)e_j$ has $|L(x_0)|\ge\rho t/(2\sqrt d)$. On the line $x=x_0+q b_1$, $|q|\le c_0t$ with $c_0=\rho/(100\sqrt d)$, one has for large $K$
\[
 |(b_1\cdot z-\partial_{b_1}\log g_0(x))L(x)+u\cdot b_1-(b_1\cdot z)L(x_0)|
 \le\tfrac14 |(b_1\cdot z)L(x_0)|.
\]
Indeed $|b_1\cdot z|\ge Kt/2$, $|\partial_{b_1}\log g_0|\le Bt$ and $|L(x)-L(x_0)|\le c_0t$. At consecutive points where the phase of $e^{i\beta\cdot x}(b_1\cdot z)L(x_0)$ is a multiple of $\pi$, $S$ alternates in sign with magnitude at least a positive constant times $Kt^2$. There are at least $c_0Kt^2/\pi-1$ such points. Equation \eqref{eq:osc-fit} extended to the line and positivity of $W_0$ force the same signs for the restriction of $P$. Choosing $0<\delta<c_0/(2\pi)$ gives more sign changes than the degree allowance, a contradiction. Thus the claimed uniform rank bound holds.

\subsection{Small balls on slices and a complex zero count}

Put $q=2d$. At any such $z$, on the $q$-plane $L_0\subset V$ perpendicular to the kernel of $J|_V$ one has $|Jv|\ge n^{-O(K)}|v|$ by the rank bound. Let $\epsilon=n^{-H}$. On every affine slice parallel to $L_0$, the set $|T_X(z)|\le2\epsilon$ has diameter at most $n^{-H+O(K)}$. Indeed apply \eqref{eq:tilt-linear} to two such points and absorb the error coefficient $n^{-E+O(K)}$ using $E/K\to\infty$.

The projection of the conditional cube onto $L_0^\perp$ has $(N_c-q)$-volume at most $2^q\binom{N_c}{q}h^{N_c-q}$. In fact every nonempty fiber has an extreme point with at least $q$ active coordinates at cube endpoints, since otherwise a nonzero direction in $L_0$ would preserve these coordinates. The projections of the corresponding codimension-$q$ faces cover the projection and each has volume at most $h^{N_c-q}$. Fubini's theorem, the slice diameter bound, and the conditional density bound give
\begin{equation}\label{eq:small-ball}
 \Prob\{|T_X(z)|\le2\epsilon\mid\text{conditioning}\}
 \le n^{-qH+qE+O(K)}.
\end{equation}
All estimates are uniform over good conditionings. The fixed center fit and plane can be chosen separately for each conditional integral.

On the sphere portion where $|e^{z\cdot z/2}|>n^{C_1K}$ the deterministic term in \eqref{eq:tilt} dominates uniformly for sufficiently large $C_1$. The remaining closed region has $|\beta|\ge Kt/2$, because otherwise that exponential exceeds $n^{K^2/4}$. On a unit neighborhood of the remaining part the derivatives of $T_X(z)$ are bounded by $n^{C_2 K}$ for some fixed $C_2$, as the real exponent changes by $O(Kt+1)$ on moving one unit. Cover it by a net of mesh $n^{-H-(C_2+1)K}$ with centers in that region. A packing bound on the real $(q-1)$-dimensional sphere gives at most $n^{(q-1)H+O(K)}$ centers. If $\inf|T_X|\le\epsilon$ there is a center with $|T_X|\le2\epsilon$. The union bound in \eqref{eq:small-ball} yields failure probability $n^{-H+qE+O(K)}\le n^{-A}$ for sufficiently large fixed $K$.

It follows from \eqref{eq:tilt} that with probability $1-O(n^{-A})$ the norm of $\nabla F_X$ is at least $n^{-C_K}$ on the sphere $|z|=Kt$ and at most $n^{C_K}$ on $|z|\le4\sqrt d Kt$ for some constant $C_K$. Apply Han, Shen and Wu \cite[Proposition 3.1]{HSW}: for a holomorphic $F$ on a neighborhood of the closed polydisk of radius $4R$, with positive minimum $m_R$ of $|\nabla F|$ on the complex sphere of radius $R$, and maximum $M_{4R}$ on that polydisk, the number of gradient zeros in the ball is at most $C_d(1+\log(M_{4R}/m_R)/\log4)^d$. Here the function is entire, $R=Kt$, the minimum is positive on the asserted event, and the polydisk lies within the larger ball used for the upper bound. Thus the complex zero count is $O((\log n)^d)$. All contacts are gradient zeros inside the smaller ball containing the data hull. Since $F_X$ depends only on the uniquely determined sample densities, this single count controls the union of all maximizing supports. This proves \eqref{eq:dim-upper} and the contact assertion of Theorem~\ref{thm:dimension}.

\section{The multidimensional Gaussian lower bound and frame law}\label{sec:dim-lower}

\subsection{Hellinger and tensor moment bounds}

Fix $G_*=\N(0,sI_d)$ and the parameters in \eqref{eq:gaussian-params}. For arbitrary fixed $A>0$ all observations are in a ball of radius $B\sqrt{\log n}$ with failure probability $O(n^{-A})$. Every fitted law is supported there. On an event with the same probability bound,
\begin{equation}\label{eq:dim-hellinger}
 \mathsf H^2(p_{\widehat G}^{\mathrm{obs}},p_{G_*}^{\mathrm{obs}})\le P(k)/n
\end{equation}
simultaneously for all fits, with $P$ a fixed polynomial. To justify this, a finite net of densities for mixing measures on the ball has logarithmic size polynomial in $k$, relative errors $\le n^{-5}$ on the data ball and $L^1$ errors $\le n^{-5}$ globally. Match all mixing moments through total degree $2L$ by a convex representation with at most $1+\binom{2L+d}{d}$ atoms, where $L$ is a large constant times $\log n$. Expanding $e^{-|x-u|^2/2}$ through power $L$ in its exponent, on a sufficiently large fixed multiple of the data ball, gives error smaller than any prescribed inverse power of $n$ by the factorial bound. The densities on this larger ball have a common inverse-polynomial lower bound. Rounding positions and probability weights on a sufficiently fine inverse-power mesh gives the required accuracy there, and the tails outside the enlarged ball are at most $n^{-10}$ by its choice. The rounded configurations have logarithmic cardinality polynomial in $k$. For each fixed net density $f$ the expectation of the square root of its likelihood ratio to the truth is at most $\exp[-n\mathsf H^2(f,p_{G_*}^{\mathrm{obs}})/2]$. A net approximation to any fit has likelihood ratio at least $1/2$ for large $n$. Markov's inequality and the union bound, with threshold a sufficiently large polynomial in $k$ including $A\log n$, give the squared Hellinger bound for the net approximation. The Hellinger triangle inequality and the $L^1$ net accuracy give \eqref{eq:dim-hellinger}.

In observation coordinates $y=cX$ and mixing coordinates $z=eu$, let $p_0$ and $\gamma_d$ be the densities of $\N(0,(w/2)I_d)$ and $\N(0,(v/w)I_d)$, respectively, and $K_z^{\rm obs}(y)$ the density of $\N(cz/e,c^2I_d)$. Express the rescaled fitted mixing probability as $\gamma_d\dd\nu$ with $\nu=\sum_i(\lambda_i/\gamma_d(z_i))\delta_{z_i}$. The corresponding true measure is Lebesgue measure. The upper theorem guarantees finiteness on the high-probability event. Let $h_\alpha(y)=\prod_j h_{\alpha_j}(y_j)$ be tensor Hermite functions, orthonormal on $\R^d$. For $0<r'<1$, Mehler's formula (the product of the one-dimensional generating function identity) is
\begin{equation}\label{eq:dim-mehler}
 \begin{aligned}
 \sum_\alpha (r')^{|\alpha|}h_\alpha(y)h_\alpha(z)
 &=[\pi(1-(r')^2)]^{-d/2}\\[-3pt]
 &\quad\times\exp\left[-\frac{1-r'}{4(1+r')}|y+z|^2
       -\frac{1+r'}{4(1-r')}|y-z|^2\right].
 \end{aligned}
\end{equation}
For a direct derivation in one variable, the generating function gives $\operatorname{He}_j(u)=\E(u+iZ)^j$ with $Z$ standard Gaussian. Use independent Gaussians for the two factors, sum the absolutely integrable exponential series and evaluate the Gaussian integrals. This gives \eqref{eq:dim-mehler} on taking products. Substitution of $r'=e^{-a}$ and square completion identify the kernel $\gamma_d(z)K_z^{\rm obs}(y)/\sqrt{p_0(y)}$ with a fixed positive constant times this expression. Its diagonal at $r'=e^{-2a}$ is a constant times $p_0(y)$, hence $\sup_y|h_\alpha(y)|/\sqrt{p_0(y)}\le C_s e^{a|\alpha|}$.

Test the difference of the fitted and true observation densities in $y$ against $h_\alpha/\sqrt{p_0}$. Integrating the kernel by orthogonality gives a constant times $e^{-a|\alpha|}h_\alpha(z)$. The kernel expansion converges in Lebesgue $L^2$ by its diagonal at the squared ratio, and the supremum bound just given justifies the integrated density test. Decomposing the difference as $2\sqrt{p_0}(\sqrt{\widehat p}-\sqrt{p_0})+(\sqrt{\widehat p}-\sqrt{p_0})^2$ and using \eqref{eq:dim-hellinger} yields
\begin{equation}\label{eq:dim-moment}
 \left|\int h_\alpha(\dd\nu-\dd z)\right|
 \le P(k)e^{-a(k-|\alpha|)}\qquad (|\alpha|\le k),
\end{equation}
where the polynomial may change. Indeed the first term is at most $2\mathsf H(\widehat p,p_0)$ by orthogonality and the second at most $C_s e^{a|\alpha|}\mathsf H^2(\widehat p,p_0)$. For every deterministic sequence with squared Hellinger error $\le e^{-2ak+o(k)}$ as $k\to\infty$, the same argument proves \eqref{eq:dim-moment} with $e^{o(k)}$ in place of $P(k)$ and arbitrary finite fitted support.

\subsection{The frame and its leverage measure}

Let $N=\lfloor k/2-\sqrt k\rfloor$ and $D_N=\binom{N+d-1}{d}$. Let $V_N(z)$ be the column of $\phi_\alpha(z)=2^{-d/4}h_\alpha(z/\sqrt2)$ for $|\alpha|<N$, with $K_N(z,y)=V_N(z)^{\mathsf T}V_N(y)$. Put $x=z/(2\sqrt N)$. For every fixed polynomial $P_0$ in $x$,
\begin{equation}\label{eq:dim-gram}
 \left\|\int P_0(x)V_N(z)V_N(z)^{\mathsf T}(\dd\nu-\dd z)\right\|_{\rm op}=o(1).
\end{equation}
Each entry of the integrand belongs to the span of the $h_\alpha$ through total degree $2N-2+\deg P_0$, since it is a polynomial of that degree times $e^{-|z|^2/2}$. Its Lebesgue $L^2$ norm is polynomially bounded: using $r'=e^{-1/N}$ in the diagonal of \eqref{eq:dim-mehler} gives $|\phi_\alpha(z)|^2\le C N^{d/2}e^{-c_1|z|^2/N}$ uniformly for $|\alpha|<N$. Apply \eqref{eq:dim-moment} to the polynomially many coefficients and entries; the saving $e^{-2a\sqrt k+O(1)}$ dominates the polynomial factors. In the deterministic approximation setting choose $N=\lfloor k/2-r_k\rfloor$ with $r_k=o(k)$ sufficiently large to absorb the subexponential moment error and fixed polynomial powers of $k$. This proves \eqref{eq:dim-gram} there as well.

Take the matrix $D$ with rows $\sqrt{\lambda_i/\gamma_d(z_i)}V_N(z_i)^{\mathsf T}$. Equation \eqref{eq:dim-gram} with $P_0=1$ gives $D^{\mathsf T}D=I+o(1)$ in operator norm and thus at least $D_N$ rows. The leverage scores $\ell_i$ in Theorem~\ref{thm:geometry} are the diagonals of $DD^{\mathsf T}$, each at most $1+o(1)$, with sum $D_N(1+o(1))$. This gives the lower bound with factor $1-o(1)$ in every dimension.

\begin{lemma}[Local total-degree kernel]\label{lem:local-ball}
Uniformly for $x,h$ in bounded sets,
\begin{equation}\label{eq:ball-kernel}
 N^{-d/2}K_N(2\sqrt N x,2\sqrt N x+h/\sqrt N)
 =\frac1{(2\pi)^d}\int_{|\xi|^2<1-|x|^2}\cos(h\cdot\xi)\dd\xi+o(1).
\end{equation}
\end{lemma}
\begin{proof}
Take arbitrary sequences of bounded $x,h$ converging to fixed limits, using the same notation for those limits. Assign $|\alpha|/N$ the signed mass $N^{-d/2}\phi_\alpha(2\sqrt N x)\phi_\alpha(2\sqrt N x+h/\sqrt N)$. By \eqref{eq:dim-mehler} with $r'=e^{-\tau/N}$ the Laplace transform at each $\tau>0$ tends to
\[
 (4\pi\tau)^{-d/2}e^{-\tau|x|^2-|h|^2/(4\tau)}
 =(2\pi)^{-d}\int e^{-\tau(|x|^2+|\xi|^2)}\cos(h\cdot\xi)\dd\xi.
\]
The variation of the signed measure is dominated by the mean of its two positive diagonal measures, which have the corresponding transforms with $h=0$. Weight these measures by $e^{-u}$ in the energy variable $u$ and map $u\mapsto e^{-u}$ into $[0,1]$. Convergence of transforms at positive integers gives convergence of all polynomial moments of the weighted measures. The variation bound and polynomial approximation imply weak convergence to the weighted pushforward of the displayed limiting integral. The limiting diagonal measures have no mass at $u=1$. Thus continuous approximation of the indicator of $[0,1)$ and removal of the weight there recover the signed integral with energy less than one. This proves \eqref{eq:ball-kernel}, uniformly by the subsequence argument on compact sets.
\end{proof}

Taking normalized traces in \eqref{eq:dim-gram} gives convergence of all fixed polynomial integrals against the leverage measure to those of the Lebesgue trace density $(2\sqrt N)^d K_N(2\sqrt N x,2\sqrt N x)/D_N$. Equation \eqref{eq:ball-kernel} gives its limit $\rho_d(x)$, while Mehler's bound at $r'=e^{-1}$ bounds this density for sufficiently large $|x|$ by $C\exp(-c_2N|x|^2)$. This gives convergence for all polynomial moments of the trace. The integral of $\rho_d$ is one, since integrating the cross-sectional ball volumes gives $|B_{2d}|=\pi^d/d!$. On the stochastic event the fitted $x_i$ stay in a fixed ball by the hull bound. Thus polynomial approximation yields \eqref{eq:leverage}. For deterministic approximants, the even moment bounds give tightness and uniform integrability of every lower moment. Any limit is supported in the closed unit ball by the bounds for arbitrarily high even radial moments. Polynomial approximation there identifies the same limit. In particular the unweighted measure normalized by $D_N$ asymptotically dominates the leverage measure against nonnegative continuous tests, since $\ell_i\le1+o(1)$.

\subsection{A strict excess over the rank bound in dimension at least two}

\begin{lemma}[The ball Fourier obstruction]\label{lem:ball-zero}
For $d\ge2$ let $b_d(r)=\int_{B_d}\cos(r\xi_1)\dd\xi$. A configuration of distinct points in a ball of radius $L$ whose every pairwise distance is a zero of $b_d$ has $o(L^d)$ points uniformly as $L\to\infty$.
\end{lemma}
\begin{proof}
The positive zeros stay away from zero since $b_d(0)>0$. Also the difference of any two zeros tending to infinity has distance $o(1)$ from $\pi\mathbb Z$. In fact integration by parts using the slice density proportional to $(1-y^2)^{(d-1)/2}$ for $y\in[-1,1]$ gives $b_d''+(d+1)b_d'/r+b_d=0$. For $u=r^{(d+1)/2}b_d$ this becomes $u''+u=(d^2-1)u/(4r^2)$. Rotate the pair $(u,u')$ backward by the free oscillator flow. Its derivative has norm at most $C_d/r^2$ times its norm. Integrating this bound shows its norm is bounded above and bounded away from zero on $[1,\infty)$, since the nonzero solution never has simultaneous vanishing value and derivative. Integrability also shows the rotated pair converges with error $O(1/r)$ to a nonzero vector. Thus $u(r)=a_0\cos(r-\theta)+O(1/r)$ with $a_0>0$, proving the assertion about zero differences.

If some sequence of configurations has at least $cL^d$ points, a pair has distance bounded by a constant depending only on $c,d$, by packing. Translate one point to zero and extract a subsequence on which the other $p_L$ tends to $p\ne0$, using the separation of zeros from zero. For any sequence of other points $y_L$ with $y_L/L\to y\ne0$ both $|y_L|$ and $|y_L-p_L|$ are zeros tending to infinity. Their difference tends to $p\cdot y/|y|$, which must belong to $\pi\mathbb Z$. All rescaled points therefore cluster on a compact null set in the ball of radius two, consisting of zero and finitely many direction level sets $p\cdot y/|y|\in\pi\mathbb Z$. These sets are null for $d\ge2$. The rescaled points are separated by at least $c_d/L$, so the disjoint balls of radius $c_d/(3L)$ about them have volume bounded below while lying in shrinking neighborhoods of this null set. This contradicts continuity of Lebesgue measure from above.
\end{proof}

Consider any sequence of finite matrices with rows positive multiples of $V_N(z_i)^{\mathsf T}$ such that $\norm{D^{\mathsf T}D-I}\to0$. Suppose a collection of rows in $|z_i|\le\sqrt N$ has diagonals $\ell_i$ tending uniformly to one. We claim its cardinality is $o(N^d)$. For distinct such rows their normalized kernel inner products tend uniformly to zero by the $2$-by-$2$ principal minors of the positive semidefinite matrix $(1+\norm{D^{\mathsf T}D-I})I-DD^{\mathsf T}$. If the collection has at least $cN^d$ rows for some $c>0$, partition the ball $|z|\le\sqrt N$ into cubes of side $L/\sqrt N$ for any fixed large $L$. One cube has at least $c'_d c L^d$ such rows for all sufficiently large $N$. Keep a fixed integer number of them of this order, center at one row, and rescale relative positions by $\sqrt N$. Their positions have subsequential limits in a ball of radius $\sqrt d L$, and the center in scaled coordinates $x_0$ satisfies $|x_0|\le1/2$. The normalized inner products and \eqref{eq:ball-kernel} force every distinct pair to have limiting difference $h$ satisfying $b_d(\sqrt{1-|x_0|^2}|h|)=0$. In particular no pair coincides in the limit. Multiplying the configuration by $\sqrt{1-|x_0|^2}$ gives a configuration of positive density at scale $L$ forbidden by Lemma~\ref{lem:ball-zero} for sufficiently large fixed $L$. The claim follows.

Let $m_d=\int_{|x|\le1/2}\rho_d(x)\dd x>0$. By the claim there exists a dimension-only $\tau_d\in(0,1/2)$ such that for all large $N$, if $\norm{D^{\mathsf T}D-I}\le\tau_d$, at most $m_dD_N/4$ rows with $|x_i|\le1/2$ have $\ell_i\ge1-\tau_d$. Otherwise taking thresholds tending to zero along dimensions of the space tending to infinity contradicts the claim. The leverage law \eqref{eq:leverage} and each diagonal bound $\ell_i\le1+o(1)$ imply that at least $m_dD_N/2$ rows in this region have scores below $1-\tau_d$ for large $N$. If the total number of rows is $J$, then
\[
 D_N(1-o(1))\le\sum_i\ell_i\le(1+o(1))J-\tau_d m_d D_N/2.
\]
Thus $\liminf J/D_N\ge1+\tau_d m_d/2$. Take $\eta_d=\tau_d m_d/8$. Since $D_N\sim(k/2)^d/d!$, this proves \eqref{eq:dim-lower} on the high-probability event from \eqref{eq:dim-hellinger}. The margin in the choice of $\eta_d$ will also apply to deterministic approximants and cubature. Together with Section~\ref{sec:dim-upper}, this completes Theorem~\ref{thm:dimension}.

\section{Bulk holes, approximation and cubature}\label{sec:dim-consequences}

\subsection{A uniform bound on microscopic bulk holes}

For any sequence of centers $z=2\sqrt N x_N$ with $x_N\to x$, $|x|\le r<1$, choose a smooth real function $\chi$ zero on a neighborhood of $[1,\infty)$. Write $c_j=\chi(j/N)$ and
\[
 F(y)=\sum_\alpha c_{|\alpha|}\phi_\alpha(z)\phi_\alpha(y).
\]
The diagonal Laplace transform argument of Lemma~\ref{lem:local-ball} gives
\[
 N^{-d/2}\norm F_2^2\longrightarrow (2\pi)^{-d}\int_{\R^d}\chi(|x|^2+|\xi|^2)^2\dd\xi.
\]
The same argument for the energy-indexed measures with weights $N^{-d/2}|\nabla\phi_\alpha(z)|^2/N$ inserts $|\xi|^2$ in the limiting integral. To check this, differentiate \eqref{eq:dim-mehler} once in each argument after the scaling defining $\phi_\alpha$, contract the coordinates and set them equal. The Gaussian factor for the scaled kernel is $\exp(-A_1|z+y|^2-B_1|z-y|^2)$, with $A_1=(1-r')/(8(1+r'))$, $B_1=(1+r')/(8(1-r'))$ and $r'=e^{-\tau/N}$. The diagonal multiplier divided by $N$ is $(2d(B_1-A_1)+16A_1^2|z|^2)/N\to d/(2\tau)$, the factor obtained by inserting $|\xi|^2$ in the Gaussian integral. Termwise differentiation is justified by exponential summability, using the adjacent-index derivative formula and a slightly larger Mehler ratio.

For a multi-index $\beta$ with $m=|\beta|$ the coefficient of $\phi_\beta(y)$ in $(y_j-z_j)F(y)$ equals
\begin{align*}
 &\sqrt{\beta_j}(c_{m-1}-c_m)\phi_{\beta-e_j}(z)
   +\sqrt{\beta_j+1}(c_{m+1}-c_m)\phi_{\beta+e_j}(z)\\
 &\hspace{35mm}=-\frac2N\chi'(m/N)\partial_j\phi_\beta(z)+E_{\beta j}.
\end{align*}
This follows from the recurrence for $z_j\phi_\beta$ as the sum of the adjacent functions with the square-root coefficients, and the corresponding formula for $2\partial_j\phi_\beta$ as their difference. A term with negative index is zero. Taylor's theorem bounds the coefficients of the adjacent functions in the remainder by $O(N^{-3/2})$; their squared sum thus satisfies $\sum_{\beta,j}|E_{\beta j}|^2=O(N^{d/2-3})$ by the diagonal of \eqref{eq:ball-kernel}. All the functions of $y$ here belong to the span with degrees below $N$ for large $N$. The squared norms transfer to $\nu$ with relative error $o(1)$ by \eqref{eq:dim-gram} with $P_0=1$. The minimum squared distance to a fitted node is at most the mean squared distance for the measure $F(y)^2\dd\nu(y)$ divided by its mass. By the preceding limits and remainder estimate,
\[
 \limsup N\min_i|z_i-z|^2
 \le\frac{4\int |\xi|^2\chi'(|x|^2+|\xi|^2)^2\dd\xi}{\int \chi(|x|^2+|\xi|^2)^2\dd\xi}
\]
when the denominator is positive. Take $\chi(u)=\psi((u-|x|^2)/(1-|x|^2))$ and rescale $\xi=\sqrt{1-|x|^2}\,\zeta$. The right side becomes $(1-|x|^2)^{-1}$ times the quotient in \eqref{eq:hole-constant}. Take the infimum over admissible $\psi$ and use subsequence compactness of the centers to prove the first inequality in \eqref{eq:hole}. The constant is positive by the one-dimensional Poincar\'e inequality on lines through the ball. Radial integration for the trial function $f=1-|\xi|^2$ inside the ball gives quotient $d(d+4)/2$. Smooth cutoffs in a shrinking boundary layer approximate this function in the Sobolev norm, because it vanishes linearly at the boundary. This proves the second inequality and completes Theorem~\ref{thm:geometry}.

\subsection{Deterministic approximation}

For probability laws with finite support and squared Hellinger error $\le e^{-2ak+o(k)}$ to the Gaussian output, the deterministic moment test \eqref{eq:dim-moment} and frame estimate \eqref{eq:dim-gram} hold with $N=\lfloor k/2-r_k\rfloor$, $r_k=o(k)$ chosen as above. The deterministic version of the leverage law and the entire strict-excess argument give $J\ge(1+\eta_d)(k/2)^d/d!$ eventually for $d\ge2$. The hole argument also applies directly to these laws.

This count lower bound rules out infimum zero for fixed finite $J$, since otherwise a sequence with $k\to\infty$ and at most $J$ locations would violate it. Taking $k$ equal to the negative logarithm of approximation error divided by $2a$ along sequences of near-optimal approximants gives \eqref{eq:approx-d}. For the other direction choose sample sizes $n$ with $\log n$ a sufficiently small fixed positive multiple of $J^{1/d}$. By \eqref{eq:dim-upper} and \eqref{eq:dim-hellinger}, for all sufficiently large $J$ there exists a realization with at most $J$ fitted points and squared Hellinger error $P(k)/n\le\exp(-c_{s,d}J^{1/d})$. This proves Theorem~\ref{thm:approx-d}.

\subsection{Positive Gaussian cubature}

For a positive cubature formula for the standard Gaussian measure integrating polynomials of degree at most $2m$, write $\nu$ for its discrete cubature measure divided at its nodes by the standard Gaussian density. Take $N=\lfloor m-\sqrt m\rfloor$. Equation \eqref{eq:dim-gram} then has exactly zero error for sufficiently large $m$ for each fixed $P_0$: each integrand divided by the standard Gaussian density is a polynomial of degree at most $2N-2+\deg P_0$. The deterministic tightness and trace argument gives the leverage law, and the strict-excess argument yields $J\ge(1+\eta_d)\binom{m+d}{d}$ for large $m$ by the margin in $\eta_d$ and $D_N\sim\binom{m+d}{d}$. For approximate cubature on polynomial squares with vanishing uniform relative error, polarization and operator norm duality bound the associated bilinear form error by the same vanishing error times the product of the Gaussian norms. For \eqref{eq:dim-gram} absorb the fixed polynomial $P_0(z/(2\sqrt N))$ into one factor. By the adjacent-index recurrence for $z_j/(2\sqrt N)$, this multiplication has bounded operator norm from the degree space through $N-1$ to the one through $N-1+\deg P_0<m$ for large $m$. Therefore \eqref{eq:dim-gram} continues to hold with error $o(1)$. Since the weights are positive, the frame and strict-excess arguments apply unchanged, giving Corollary~\ref{cor:cubature}.

\section{Coordinates, likelihood bounds and Hermite functions on the line}\label{sec:prelim}

Set $Y_i=cX_i$. Let $p_0(y)$ be the density of $\N(0,w/2)$, and $K_z(y)$ that of $\N(cz/e,c^2)$. Express the rescaled mixing law as $\gamma(z)\dd\nu(z)$, writing $\nu_*$ for the true measure and $\widehat\nu$ for the fitted measure. In these coordinates the true and fitted observation densities are $p$ and $\widehat p$, respectively, and $p=p_0r$. The condition \eqref{eq:class} implies that for each $\eta>0$ there is $A_\eta<\infty$ depending only on $s,b,\eta$ such that
\begin{equation}\label{eq:ratio}
 \begin{aligned}
 e^{-A_\eta-\eta z^2}&\le W(z)=\frac{\dd\nu_*}{\dd z}\le e^{A_\eta+\eta z^2},\\
 e^{-A_\eta-\eta y^2}&\le r(y)\le e^{A_\eta+\eta y^2}.
 \end{aligned}
\end{equation}
The first claim follows by rescaling. For the second, the ratio $r(y)$ is the conditional average of $W(Z)$ given $Y=y$ under the jointly Gaussian reference law, whose conditional mean is linear in $y$ and whose conditional variance is constant and positive. Integrating the upper and lower Gaussian bounds for arbitrarily small $\eta$ gives the desired inequalities.

In particular the logarithms of both ratios are uniformly $o(k)$ in absolute value on each fixed multiple of the $\sqrt k$ interval. All stochastic estimates below are uniform over \eqref{eq:class} and simultaneous over the maximizers. An upper bound with error $o(k)$ in its exponent means that the error can be chosen deterministic, with ratio to $k$ tending to zero, on events of probability tending to one. For estimates indexed by $j\ge0$ we use the analogous uniform meaning of $o(k+j)$. The symbol $P(k)$ denotes a positive polynomial bound which may change between occurrences.

Put
\begin{equation}\label{eq:R}
 R=\sqrt{aw}>1,\qquad I_k=[-R_k,R_k]\sqrt{2k},\qquad R_k=R+o(1)\quad(R_k>R).
\end{equation}
The strict inequality follows from $\atanh(1/w)>1/w$. Since $n=e^{2ak}$, the Gaussian tail bound from \eqref{eq:ratio} allows $R_k$ to be chosen deterministically so that all observations are in $I_k$ with probability tending to one uniformly. Projection onto the data hull strictly increases each likelihood factor for mass outside the hull. Consequently every maximizer is supported in the hull, and existence follows by compactness of the probabilities on this interval and continuity of the likelihood.

\begin{lemma}[Likelihood and density bounds]\label{lem:likelihood}
Let $q_i=\widehat p(Y_i)/p(Y_i)$ and $L=\sum_i\log q_i$. With probability tending to one,
\begin{equation}\label{eq:net-bound}
 \sum_i\frac{1}{np(Y_i)}\le P(k),\qquad
 0\le L,\qquad L+n\mathsf H^2(\widehat p,p)\le P(k).
\end{equation}
\end{lemma}
\begin{proof}
The expectation of the first sum truncated to $I_k$ equals its length. Markov's inequality and \eqref{eq:R} give the first bound. The likelihood comparison with the true law gives $L\ge0$.

On the hull event the rescaled mixing locations lie in a fixed multiple of $[-\sqrt k,\sqrt k]$. Densities of all probability measures on this larger interval admit a finite net of logarithmic size $P(k)$ with relative error at most $n^{-6}$ on a sufficiently large fixed multiple of $[-\sqrt k,\sqrt k]$ in observation coordinates, and $L^1$ error at most $n^{-6}$ globally. To see this, choose the observation interval large enough for uniform Gaussian tails outside it to have mass at most $n^{-10}$. On this interval every density has a common inverse-polynomial lower bound in $n$, because both the observation and the locations are $O(\sqrt k)$. Taylor-expand $\exp(-(y-cz/e)^2/(2c^2))$ through degree $D=\lceil A\log n\rceil$ in the squared displacement. The remainder is bounded by the $(D+1)$st power of the largest squared displacement divided by $(D+1)!$, including the fixed variance factor. This bound is smaller than any prescribed inverse power of $n$ by increasing $A$. Match the moments in $z$ through degree $2D$ by a convex representation with at most $2D+1$ atoms. Round the atom positions on an inverse-power mesh and the weights in a rational probability simplex with an inverse-power mesh. The density and its first position derivative are bounded, so increasing the mesh exponent gives the required relative and absolute accuracy. The number of rounded configurations is $\exp(O((\log n)^2))$.

For any fixed net density $f$, independence gives
\[
 \E\exp\left(\frac12\sum_{i=1}^n\log\frac{f(Y_i)}{p(Y_i)}\right)
 =\left(1-\frac12\mathsf H^2(f,p)\right)^n
 \le\exp\left(-\frac n2\mathsf H^2(f,p)\right).
\]
Markov's inequality and a union bound imply that for every net density simultaneously its log-likelihood ratio plus $n\mathsf H^2(f,p)$ is at most $P(k)$, with probability tending to one. Use the relative accuracy at the sample and $\mathsf H^2(f,\widehat p)\le\norm{f-\widehat p}_1$ with the Hellinger triangle inequality to obtain \eqref{eq:net-bound}, enlarging the polynomial if necessary.
\end{proof}

Define the entire function
\begin{equation}\label{eq:H}
 H(z)=\gamma(z)\left(n-\sum_{i=1}^n\frac{K_z(Y_i)}{\widehat p(Y_i)}\right).
\end{equation}
The directional derivative toward a point mass gives $H\ge0$ on the real axis, and $\int H\dd\widehat\nu=0$. The bracket tends to $n$ at real infinity, so $H$ is nonzero as an entire function. All real zeros have multiplicity at least two. Projection of a location outside the data hull strictly increases every kernel value at the sample, hence there are no contacts outside the hull. Compactness and isolation of zeros now give finiteness of the contact set and of the support of each maximizer. Moreover,
\begin{equation}\label{eq:score}
 0\le\int H\dd\nu_*=\sum_i(1-1/q_i)\le L,
 \qquad \sum_i(1-1/q_i)^2\le P(k).
\end{equation}
Indeed $\sum_i(1/q_i-1+\log q_i)\le L$. For $t>0$ there is an absolute constant $A$ such that $(t-1)^2\le A[(t-1-\log t)+(t-1-\log t)^2]$, by Taylor expansion near one and the behavior at zero and infinity. Apply this with $t=1/q_i$ and use \eqref{eq:net-bound}.

\subsection{Hermite estimates}

Let $\operatorname{He}_j$ be the probabilists' Hermite polynomials, defined by the generating function $\exp(tu-t^2/2)=\sum_{j\ge0}\operatorname{He}_j(u)t^j/j!$. Use the real orthonormal Hermite functions
\[
 h_j(y)=\pi^{-1/4}\frac{\operatorname{He}_j(\sqrt2 y)}{\sqrt{j!}}e^{-y^2/2}.
\]
Mehler's identity and square completion give, for positive constants $A,A'$ depending only on $s$,
\begin{equation}\label{eq:mehler}
 \frac{\gamma(z)K_z(y)}{\sqrt{p_0(y)}}
 =A\sum_{j\ge0}e^{-aj}h_j(y)h_j(z)
 =A'e^{-z^2/(2w)}e^{-w(y-z/C)^2/2}.
\end{equation}
Here $\coth a=w$ and $w/C=\sqrt{2s}$. For $z=\sqrt{2k}(x+it)$ and $l>0$ the complex diagonal identity is
\begin{equation}\label{eq:diagonal}
 \sum_{j\ge0}e^{-2lj}|h_j(z)|^2
 =A_l\exp\{2k(-x^2\tanh l+t^2\coth l)\},\quad
 A_l=\frac{\pi^{-1/2}}{\sqrt{1-e^{-4l}}}.
\end{equation}
For a derivation, write $\operatorname{He}_j(u)=\E(u+iZ)^j$ for a standard Gaussian $Z$, a consequence of the generating function. Use independent Gaussians for the two factors in the Mehler sum, sum the exponential series of their product, and evaluate the resulting two Gaussian integrals. Absolute integration follows from $2|ab|\le |a|^2+|b|^2$ for each fixed series ratio in $(0,1)$. Substitution of $e^{-a}$ gives \eqref{eq:mehler}, and substitution of $e^{-2l}$ with conjugate arguments gives \eqref{eq:diagonal}. Orthogonality follows by integrating the product of the generating functions.

For $j>0$ define for $T\ge0$
\begin{equation}\label{eq:Jj}
 J_j(T)=\begin{cases}
 0,& T\le\sqrt{2j},\\
 \dfrac T2\sqrt{T^2-2j}-j\arcosh\dfrac{T}{\sqrt{2j}},& T>\sqrt{2j},
 \end{cases}
 \qquad J_0(T)=T^2/2.
\end{equation}
There is an absolute constant $A_0$ such that
\begin{equation}\label{eq:real-hermite}
 |h_j(\pm T)|\le A_0(j+1)^{A_0}e^{-J_j(T)}.
\end{equation}
Indeed the square root of \eqref{eq:diagonal} bounds $|h_j(T)|$ by $A_l^{1/2}e^{lj-T^2\tanh l/2}$. The optimal $l$ is $\arcosh(T/\sqrt{2j})$ outside the turning radius and zero inside. Increase $l$ to at least $1/(j+1)$ at bounded exponential cost to control the prefactor. The case $j=0$ is explicit. We will also use
\begin{equation}\label{eq:J-derivative}
 \partial_j J_j(T)=-\arcosh_+\big(T/\sqrt{2j}\big),
\end{equation}
where $\arcosh_+$ is zero for arguments at most one. This follows by differentiation, extending across the turning point.
By \eqref{eq:ratio} and \eqref{eq:real-hermite}, uniformly as $j\to\infty$,
\begin{equation}\label{eq:hermite-norms}
 \int|h_j|\dd\nu_*\le e^{o(j)},\qquad
 \norm{h_j\sqrt r}_2+\norm{h_j/\sqrt r}_2\le e^{o(j)}.
\end{equation}
For these bounds split at a sufficiently large fixed multiple of $\sqrt{j+1}$, using \eqref{eq:ratio} on the inner interval and $J_j(T)\ge c_0T^2$ outside for some $c_0>0$. The Gaussian tail there absorbs the density-ratio bounds. The same estimates justify the integrated Hermite expansions by absolute convergence on compact sets of complex arguments, using \eqref{eq:diagonal} with $0<l<a$.

\section{Moment tests and the one-sided error at the observation edge}\label{sec:edge}

Let $m_0$ be the least even integer at least $k$. The following moment test will also be used for deterministic finite approximants.
\begin{lemma}[Hermite moment test]\label{lem:moment}
On the event \eqref{eq:net-bound}, for $0\le j\le m_0$,
\begin{equation}\label{eq:moment}
 e^{a(k-j)}\left|\int h_j\dd(\widehat\nu-\nu_*)\right|\le e^{o(k)}.
\end{equation}
More generally, for any $k\to\infty$ and a finitely supported mixing probability with observation density $\widetilde p$ and $\mathsf H^2(\widetilde p,p)\le e^{-2ak+o(k)}$, the same estimate holds with its transformed measure $\widetilde\nu$ in place of $\widehat\nu$.
\end{lemma}
\begin{proof}
Test $e^{ak}(\widehat p-p)$ against $h_j/\sqrt{p_0}$. By \eqref{eq:mehler} and orthogonality, the result is a fixed positive constant times $e^{a(k-j)}\int h_j\dd(\widehat\nu-\nu_*)$. Decompose
\[
 \widehat p-p=2\sqrt p(\sqrt{\widehat p}-\sqrt p)+(\sqrt{\widehat p}-\sqrt p)^2.
\]
The first term is bounded by $2e^{ak}\mathsf H(\widehat p,p)\norm{h_j\sqrt r}_2=e^{o(k)}$. For the second use \eqref{eq:diagonal} at $l=a$ on the real line and $\tanh a=1/w$. It gives $\sup|h_j|/\sqrt{p_0}\le A_1e^{aj}$ for a fixed constant $A_1$. The resulting bound is $e^{ak}\mathsf H^2(\widehat p,p)A_1e^{aj}\le e^{o(k)}$ for $j\le m_0$. The same argument with $\widetilde p$ uses only the stated Hellinger error and applies without a hull restriction.
\end{proof}

\begin{lemma}[Rank lower bound and a tail moment]\label{lem:rank}
For every fixed $\epsilon\in(0,1)$, with probability tending to one,
\begin{equation}\label{eq:lower-count}
 \#\supp(\widehat G)\ge \left\lfloor(1-\epsilon)k/2\right\rfloor+1.
\end{equation}
The same lower bound holds eventually for the finitely supported approximants in Lemma~\ref{lem:moment}. In addition the fitted law satisfies
\begin{equation}\label{eq:tail-moment}
 \int e^{-J_{m_0}(|z|)}\dd\widehat\nu(z)\le e^{o(k)}.
\end{equation}
\end{lemma}
\begin{proof}
Let $h=\lfloor(1-\epsilon)k/2\rfloor$ and let $Q$ be any real polynomial of degree at most $h$ normalized by $\int Q(z)^2e^{-z^2/2}\dd z=1$. Expand $Q(z)e^{-z^2/4}$ in the orthonormal functions $2^{-1/4}h_j(z/\sqrt2)$ through degree $h$. By Cauchy--Schwarz and \eqref{eq:real-hermite}, $F(z)=Q(z)^2e^{-z^2/2}$ has polynomially bounded $L^2$ norm and has integral $1-o(1)$ on a sufficiently large fixed multiple of $[-\sqrt k,\sqrt k]$. Thus $\int F\dd\nu_*\ge e^{-o(k)}$. Expanding $F$ in the $h_j$ through degree $2h$ and using \eqref{eq:moment} and Cauchy--Schwarz gives an error at most $\exp(-a\epsilon k+o(k))$ when replacing $\nu_*$ by the fitted or approximating measure. Hence $Q$ cannot vanish at every atom. This proves \eqref{eq:lower-count}.

For \eqref{eq:tail-moment}, use the tests $Q_l(z)=h_l(z/\sqrt2)^2$, $0\le2l\le m_0$. They have polynomially bounded $L^2$ norms, belong to the span of the $h_j$ through degree $2l$ and are nonnegative. Equations \eqref{eq:moment} and \eqref{eq:hermite-norms} give $\int Q_l\dd\widehat\nu\le e^{o(k)}$ uniformly in $l$. For $T\ge2\sqrt l$ the recurrence of $\operatorname{He}_j$ gives by induction
\[
 \frac{\operatorname{He}_{j+1}(T)}{\operatorname{He}_j(T)}
 \ge\frac{T+\sqrt{T^2-4j}}2,\qquad 0\le j<l.
\]
Indeed $\operatorname{He}_{j+1}=T\operatorname{He}_j-j\operatorname{He}_{j-1}$ and the right side decreases with $j$. Integrate the logarithm of the right side from $0$ to $l$ to lower bound $\log\operatorname{He}_l(T)$. Twice that integral minus $T^2/2$ and $l\log l-l$ equals $-J_{2l}(T)$, by differentiation in $l$ and the value at zero. Stirling's formula then gives
\[
 Q_l(T)\ge A_2^{-1}(l+1)^{-A_2}e^{-J_{2l}(T)}
 \qquad(T\ge2\sqrt l)
\]
for an absolute constant $A_2$, including $l=0$ directly. For each $T=|z|$ choose $2l$ as the largest even integer at most $\min(m_0,T^2/2)$. If $2l=m_0$, the last bound tests exactly the desired tail. Otherwise $T^2<4l+4$, and $J_{2l}(T)$ is bounded by an absolute constant by integrating $\partial_TJ_{2l}(T)=\sqrt{(T^2-4l)_+}$ above the turning radius. Thus the sum of the nonnegative tests $Q_l$ dominates a polynomial inverse times $e^{-J_{m_0}(|z|)}$ pointwise. Integrate to obtain \eqref{eq:tail-moment}.
\end{proof}

Let $f(y)$ be the observation subdensity obtained by retaining fitted locations $|z|\le\sqrt{2m_0}C$.
\begin{proposition}[One-sided edge bound]\label{prop:edge}
For each fixed $\delta>0$ there is $b_\delta>0$ such that with probability tending to one,
\begin{equation}\label{eq:edge}
 \frac{\sqrt n\,|f(y)-p(y)|}{\sqrt{p_0(y)}}\le e^{-b_\delta k}
 \quad\text{for all } |y|\ge(1+\delta)\sqrt{2k}.
\end{equation}
In particular the same bound holds with $|f-p|$ replaced by $(p-\widehat p)_+$.
\end{proposition}
\begin{proof}
Use \eqref{eq:mehler} for the coefficients of $\sqrt n(f-p)/\sqrt{p_0}$. For $j\le m_0$ the coefficient is bounded by $e^{o(k)}$. Indeed it is the moment test of Lemma~\ref{lem:moment} minus the contribution of the omitted mass, bounded using \eqref{eq:tail-moment}, \eqref{eq:real-hermite} and
\[
 J_j(T)-J_{m_0}(T)\ge a(m_0-j)\quad(T>\sqrt{2m_0}C),
\]
which follows from \eqref{eq:J-derivative}. For $j\ge m_0$ and $T\le\sqrt{2m_0}C$, that same derivative gives
\begin{align*}
 J_{m_0}(T)-J_j(T)
 &\le \int_{m_0}^j \arcosh_+(C\sqrt{m_0/u})\dd u\\
 &\le a(j-m_0)-c_1\min((j-m_0)^2/k,j-m_0)
\end{align*}
for some $c_1>0$. The integrand starts at $a$ and decreases with derivative at most $-1/(2u)$ until it reaches zero. Thereafter the deficit from $a$ is constant. The moment bound \eqref{eq:tail-moment} and the true bound \eqref{eq:hermite-norms} show that the coefficient for $j\ge m_0$ is at most
\[
 \exp\{o(k+j)-c_2\min((j-m_0)^2/k,j-m_0)\}
\]
for a fixed $c_2>0$. For $j\le(1+\delta)k$, the evaluations in \eqref{eq:edge} are exponentially beyond the Hermite turning radius, so \eqref{eq:real-hermite} gives an exponential saving uniformly. For larger $j$ sum the displayed coefficient decay times the polynomial Hermite bound. These two sums prove \eqref{eq:edge} after decreasing $b_\delta$. Finally $f\le\widehat p$, because the omitted weights are nonnegative.
\end{proof}

\section{Complex growth and saturation}\label{sec:growth}

For $Z=x+it$ put
\begin{equation}\label{eq:Un}
 U_n(Z)=\frac1k\log|H(\sqrt{2k}Z)|.
\end{equation}
Each $U_n$ is subharmonic. All the upper estimates in this section hold locally uniformly in the specified domains up to an error tending to zero in probability. We use the equivalent formulation that for each compact subset and each positive tolerance, the probability of exceeding the asserted bound by that tolerance tends to zero.

\begin{proposition}[Global and strip majorants]\label{prop:majorants}
Define
\begin{equation}\label{eq:F}
 F(Z)=\inf_{0<l\le a}\{l-x^2\tanh l+t^2\coth l\},\qquad
 F_a(Z)=a-x^2/w+wt^2.
\end{equation}
Then globally $U_n\le F+o(1)$. Put $B=CR$, $D=Re/c=B(1+1/w^2)$. On the two strips $B<|x|<D$,
\begin{equation}\label{eq:strip}
 U_n(Z)\le J(Z)+o(1),\qquad
 J(Z)=a-x^2/w+wt^2-w(|x|/C-R)^2.
\end{equation}
The function $J$ is harmonic separately on the two strips. For each fixed real $|x|>D$,
\begin{equation}\label{eq:far}
 U_n(x)=2a-(w/v)x^2+o(1).
\end{equation}
\end{proposition}

\begin{proof}[Proof of the global bound]
Expand $H=\sum_{j\ge0}d_jh_j$. On the real axis $0\le H\le n\gamma$. By \eqref{eq:score} and the lower density bound in \eqref{eq:ratio}, its Lebesgue integral on a sufficiently large fixed multiple of the $\sqrt k$ interval is at most $e^{o(k)}$. The tail integral is bounded by $n$ times a Gaussian tail and is exponentially small for a sufficiently large multiple. Therefore $\int H\dd z\le e^{o(k)}$, and \eqref{eq:real-hermite} gives $|d_j|\le e^{o(k)}$ for $j\le k$.

The alternate expression, by \eqref{eq:mehler}, is
\begin{equation}\label{eq:dj}
 d_j=Ae^{-aj}\left(n\int h_j\sqrt{p_0}\dd y-
 \sum_{i=1}^n\frac{h_j(Y_i)}{\sqrt{p_0(Y_i)}r(Y_i)q_i}\right).
\end{equation}
With $q_i$ replaced by one, the bracket is centered and has variance at most $n\norm{h_j/\sqrt r}_2^2$. Chebyshev's inequality and summation over $j$ show that with probability tending to one, simultaneously for all $j$, its absolute value is at most $\sqrt n\,k(j+1)^2\norm{h_j/\sqrt r}_2$. The correction for the factor $1/q_i$ is at most
\[
 \left(\sum_i|1-1/q_i|^2\right)^{1/2}
 \left(\sum_i\frac{|h_j(Y_i)|^2}{p_0(Y_i)r(Y_i)^2}\right)^{1/2}.
\]
By \eqref{eq:net-bound}, \eqref{eq:score}, \eqref{eq:ratio} on $I_k$, and \eqref{eq:real-hermite}, this is bounded by $\sqrt n\,e^{o(k)}$ times a polynomial in $j+1$. In particular, for all $j\ge0$,
\[
 |d_j|\le\exp\{a(k-j)+o(k+j)\}.
\]
These coefficients give the expansion of $H$ in the complex plane by \eqref{eq:mehler} and \eqref{eq:diagonal}, with absolute convergence on compact sets. The two bounds for $d_j$ imply for any fixed $0<l<a$ that
\[
 \sum_j|d_j|^2 e^{2lj}\le\exp(2lk+o(k)).
\]
Apply Cauchy--Schwarz and \eqref{eq:diagonal} to get $U_n(Z)\le l-x^2\tanh l+t^2\coth l+o(1)$ locally uniformly. Taking the infimum proves the global bound, because $F$ is continuous (as shown in Section~\ref{sec:potential}) and finitely many such $l$ suffice on a given compact set for each fixed accuracy. The endpoint $l=a$ is obtained by taking $l\uparrow a$.
\end{proof}

\begin{proof}[Proof of the strip bound]
The identity $1/w+w/C^2=w$ gives harmonicity of $J$ on each strip. Introduce
\[
 T_z(y)=\frac{\gamma(z)K_z(y)}{p(y)}
 =\frac{A'e^{-z^2/(2w)}e^{-w(y-z/C)^2/2}}{\sqrt{p_0(y)}r(y)}.
\]
The likelihood contact function decomposes as
\begin{equation}\label{eq:decomp}
 H(z)=n\E T_z(Y)-\sum_i T_z(Y_i)+\sum_i T_z(Y_i)(1-1/q_i),
\end{equation}
where $Y$ has density $p$. Consider $B<x<D$ and $z=\sqrt{2k}Z$. The modulus of $T_z(y)$ is
\[
 \frac{A' e^{k(-x^2/w+wt^2)} e^{-w(y-\sqrt{2k}x/C)^2/2}}
 {\sqrt{p_0(y)}r(y)}.
\]
On $I_k$ the last Gaussian factor in the numerator is at most $\exp\{-wk(x/C-R)^2+o(k)\}$. Hence the centered truncated sum in \eqref{eq:decomp} has variance at most
\[
 n\E[\boldsymbol 1_{I_k}(Y)|T_z(Y)|^2]\le\exp(2kJ(Z)+o(k)),
\]
by integration over $I_k$ and \eqref{eq:ratio}. The error is uniform on compact subsets of the strip. Cauchy--Schwarz with \eqref{eq:net-bound} and \eqref{eq:score} gives the bound $\exp(kJ(Z)+o(k))$ for the last sum in \eqref{eq:decomp} on the hull event. The omitted deterministic term is also bounded by this quantity. In fact $n\E[\boldsymbol 1_{I_k^c}(Y)T_z(Y)]$ is the integral of the same numerator times $\sqrt{p_0(y)}$. In the variable $h=y/\sqrt{2k}$ the quadratic exponent to minimize, apart from the constant in $Z$, is
\[
 h^2/w+w(h-x/C)^2,
 \qquad |h|\ge R_k.
\]
Its unconstrained minimizer is $h=(c/e)x<R$, and its constrained minimum is at $R_k$. Since $R^2/w=a$, the claimed exponent follows, with at most a polynomial factor from the Gaussian integral.

To obtain local uniformity for the centered truncated sum, write $J$ as the real part of an analytic quadratic $Q$ on the strip. Multiply the centered truncated sum by $e^{-kQ(Z)}$. On a slightly larger compact neighborhood its integrated second moment is $e^{o(k)}$ or smaller. Markov's inequality and the submean inequality for the squared modulus of this analytic function give the bound $e^{o(k)}$ uniformly on the smaller compact set. This proves \eqref{eq:strip} on the positive strip. Reflection in the imaginary axis gives the negative strip by the same argument.
\end{proof}

\begin{proof}[Proof of \eqref{eq:far}]
The hull of the data in mixing coordinates has endpoints of absolute value at most $\sqrt{2k}(D+o(1))$. For fixed $x>D$, the original real input $\sqrt{2k}x/e$ exceeds the upper observation endpoint by a fixed positive multiple of $\sqrt k$. Comparing each kernel with its value at that endpoint shows a factor at most $e^{-c_x k}$ for some $c_x>0$. By nonnegativity of $H$ at the endpoint, the sum subtracted from $n$ in \eqref{eq:H} is at most $ne^{-c_x k}$. Then $H(\sqrt{2k}x)=n\gamma(\sqrt{2k}x)(1+O(e^{-c_x k}))$, giving \eqref{eq:far}. The negative case follows by reflection.
\end{proof}

\begin{proposition}[Saturation between the harmonic regions]\label{prop:saturation}
For each fixed nonempty open interval $I\subset\{x:C<|x|<B\}$ and each $\epsilon>0$,
\begin{equation}\label{eq:saturation}
 \Prob\{\exists x\in I:\ U_n(x)\ge a-x^2/w-\epsilon\}\longrightarrow1.
\end{equation}
\end{proposition}
\begin{proof}
For fixed $x$ in this range put $b_x=\sqrt{2k}x/C$ and
\[
 V_x(y)=\frac{e^{-w(y-b_x)^2/2}}{\sqrt{p_0(y)}r(y)},\qquad
 Z_x=\frac{n\E V_x(Y)-\sum_i V_x(Y_i)}{\sqrt n}.
\]
By \eqref{eq:decomp}, after dividing by $A'\sqrt n\, e^{-kx^2/w}$, the expression for $H(\sqrt{2k}x)$ becomes
\begin{equation}\label{eq:normalized-score}
 Z_x+\frac1{\sqrt n}\sum_i V_x(Y_i)(1-1/q_i).
\end{equation}
The second term is bounded below by $-e^{-\eta k}$ for some $\eta>0$ with probability tending to one, as follows. Choose $\delta>0$ with $1+\delta<|x|/C$. For $|Y_i|<(1+\delta)\sqrt{2k}$, the Gaussian in $V_x$ gives an exponential saving by separation from $b_x$, and Cauchy--Schwarz with \eqref{eq:net-bound} and \eqref{eq:score} controls the rest by $e^{o(k)}$. For the remaining $Y_i$ use $1/q_i\le P(k)$, from \eqref{eq:score}, and \eqref{eq:edge} to get
\[
 (1/q_i-1)_+
 \le \frac{P(k)e^{-b_\delta k}}{\sqrt{n p_0(Y_i)}r(Y_i)}.
\]
Multiplying by $V_x(Y_i)/\sqrt n$ and summing costs at most a factor $e^{o(k)}$ times this exponential saving because
\[
 \sum_i\frac1{np_0(Y_i)r(Y_i)^2}
 \le e^{o(k)}\sum_i\frac1{np(Y_i)}.
\]
The claim follows, uniformly for any fixed finite list of $x$.

For distinct fixed $x_1,\ldots,x_d\in I$, the variables $Z_{x_j}$ normalized by their own standard deviations converge jointly to independent standard normal variables. To verify this, first note that
\[
 \E V_x(Y)^2=\int\frac{e^{-w(y-b_x)^2}}{r(y)}\dd y=e^{o(k)}
\]
with absolute logarithm $o(k)$ by \eqref{eq:ratio} and Gaussian integration. The mean is exponentially small since it is the integral of $e^{-w(y-b_x)^2/2}\sqrt{p_0(y)}$ and $|b_x|$ is of order $\sqrt k$. For $x_j\ne x_l$ the cross second moment is exponentially small by square completion in the two separated Gaussian factors, using the same ratio bounds. Thus each variance is $e^{o(k)}$ with absolute logarithm $o(k)$, and the normalized covariances tend to zero.

Truncation to $|y-b_x|<\eta_0\sqrt{2k}$, for any sufficiently small fixed $\eta_0>0$, loses exponentially small second moment relative to the variance. On this interval $|y|/\sqrt{2k}\le R-\eta_1$ for some $\eta_1>0$ since $|x|/C<R$. By \eqref{eq:ratio} and $R^2/w=a$, $|V_x(y)|/\sqrt n$ is exponentially small uniformly there. These estimates prove the Lindeberg condition for every fixed linear combination of the centered and normalized variables, so the joint central limit theorem follows.

Let $\Phi$ be the standard normal distribution function. The limiting probability that at least one of $Z_{x_1},\ldots,Z_{x_d}$ exceeds its own standard deviation is $1-\Phi(1)^d$. On this event \eqref{eq:normalized-score} and the correction bound give the inequality in \eqref{eq:saturation} at one of these points for all sufficiently large $k$, with probability tending to one relative to the error event. Thus the limit inferior of the probability in \eqref{eq:saturation} is at least $1-\Phi(1)^d$. Choose arbitrarily large fixed $d$ to prove the proposition. The estimates are uniform over the density class, including sequences of varying truths.
\end{proof}

\section{The limiting logarithmic potential and the support law}\label{sec:potential}

\subsection{Compactness and the limiting measure}

From any subsequence of sample sizes, allowing the truths to vary in \eqref{eq:class}, take a further subsequence on which the hull bound, \eqref{eq:lower-count}, Proposition~\ref{prop:majorants} and Proposition~\ref{prop:saturation} hold almost surely asymptotically with vanishing errors. This follows by taking a countable exhaustion by compact sets, rational intervals and rational tolerances, including a fixed point $x_0>D$ for \eqref{eq:far}, and selecting summable failure probabilities. The samples can be put on a common product probability space. All the estimates are simultaneous for all maximizers. Fix a realization satisfying these properties.

\begin{lemma}[Subharmonic compactness]\label{lem:compactness}
From every further sequence one can extract $U_n\to U$ in $L^1_{\rm loc}(\C)$ for a subharmonic function $U$, with
\begin{equation}\label{eq:upper-conv}
 \limsup_n U_n(Z_n)\le U(Z)\quad\text{whenever }Z_n\to Z.
\end{equation}
Writing $\mu_n$ for $1/k$ times the counting measure of all complex zeros of $H(\sqrt{2k}Z)$ with multiplicity, one has locally weak convergence
\begin{equation}\label{eq:riesz}
 \mu_n\longrightarrow\mu=\frac{\Delta U}{2\pi}.
\end{equation}
\end{lemma}
\begin{proof}
On disks centered at $x_0$ the $U_n$ have uniform local upper bounds and a uniform lower bound at the center by \eqref{eq:far}. Jensen's formula on a larger disk gives uniform bounds for the normalized zero counts in each smaller closed disk. Also the submean inequality gives uniform $L^1$ bounds on disks centered at $x_0$, since the positive parts are uniformly bounded.

Factor the entire function on such a disk to express $U_n$ there as the logarithmic potential of its normalized zeros in the closed disk plus a harmonic remainder. The measures have subsequences converging weakly on the closed disk. Their potentials converge in $L^1$ on the smaller disks by truncating $\log|Z-\zeta|$ from below, since the truncation error in $L^1$ tends uniformly to zero as the truncation level decreases. The harmonic remainders now have uniform $L^1$ bounds on smaller disks, giving compactness for locally uniform convergence by the mean property against smooth radial bump functions and the corresponding derivative estimates. Diagonalize on increasing disks to obtain the subharmonic limit representatives, which agree on overlaps by recovery from shrinking disk averages. Apply the disk submean inequality at $Z_n$ followed by $L^1$ convergence on a fixed larger disk to get the upper bound given by the disk average of $U$ at $Z$. Sending its radius to zero proves \eqref{eq:upper-conv}. Finally $\Delta\log|Z|=2\pi\delta_0$ proves the distributional convergence in \eqref{eq:riesz}, and the local mass bounds extend it to continuous compactly supported tests.
\end{proof}

Every such limit satisfies $U\le F$ globally and $U\le J$ on the strips by local uniform upper estimates, disk averaging and continuity of the bounds. Moreover
\begin{equation}\label{eq:real-sat}
 U(x)=a-x^2/w\qquad(C\le|x|\le B).
\end{equation}
Indeed for each such $x$ choose shrinking rational intervals in $C<|x|<B$ approaching it. The almost sure versions of \eqref{eq:saturation} give witnesses converging to $x$ with tolerances tending to zero (choose the intervals and tolerances by diagonalization). Apply \eqref{eq:upper-conv} to obtain the lower bound. The upper bound follows from $U\le F\le F_a$.

\subsection{Equality on the harmonic regions}

For $Z=x+it$ off $[-1,1]$, let $l_0>0$ solve
\[
 x^2/\cosh^2l_0+t^2/\sinh^2l_0=1.
\]
The derivative in $l$ of the expression in \eqref{eq:F} shows that the infimum occurs at $\min(l_0,a)$. On the slit $[-1,1]$, it is zero by letting $l\downarrow0$. In the open ellipse $l_0<a$ off the slit, the envelope derivatives are
\[
 F_x=-2x\tanh l_0,\qquad F_t=2t\coth l_0.
\]
Writing $Z=\cosh(l_0+i\theta)$ gives
\begin{equation}\label{eq:gradient-F}
 F_x-iF_t=-2\sinh(l_0+i\theta)=-2\sqrt{Z^2-1},
\end{equation}
where the branch is asymptotic to $Z$ at infinity. Hence $F$ is harmonic in the slit ellipse. The values extend continuously to the slit, also directly seen by substituting $t=\sin\theta\sinh l_0$ into \eqref{eq:F}. The value and first derivatives at the ellipse boundary agree with those of $F_a$. This also establishes global continuity of $F$. The interior harmonic expression extends harmonically near the right ellipse vertex $C$ by \eqref{eq:gradient-F}.

\begin{lemma}[Boundary tangency]\label{lem:tangency}
Let $P$ be a boundary point of a connected domain $\Omega$ admitting an interior tangent disk at $P$. Let $U$ be subharmonic on $\Omega$ and near $P$, and $h$ harmonic in $\Omega$ with a smooth harmonic extension near $P$. Suppose $U\le h$ in $\Omega$, $U(P)=h(P)$ and $U\le h+O(|Z-P|^2)$ all around $P$. Then $U=h$ on $\Omega$.
\end{lemma}
\begin{proof}
If equality fails, $h-U$ is strictly positive in $\Omega$ by the maximum principle. On the circle of half the tangent disk's radius, concentric with that disk, its lower bound is positive by lower semicontinuity. Compare on the annulus with a sufficiently small positive multiple of the logarithm of the outer radius divided by distance to the center, zero at the outer circle. The superharmonic minimum principle gives a lower bound for $h-U$ by this function. Thus on a fixed positive fraction of each sufficiently small circle of radius $r$ centered at $P$, $h-U\ge c_3r$ for some $c_3>0$. On the whole circle its negative part is $O(r^2)$. This contradicts the submean inequality for $U-h$ at $P$.
\end{proof}

At $P=C$, take $\Omega$ to be the slit ellipse and $h=F$ its harmonic expression there. The domain admits an interior tangent disk avoiding the slit. Equation \eqref{eq:real-sat} gives equality at $P$. Globally $U\le F_a$, and $F_a$ matches the value and first derivatives of the harmonic extension at $C$. Hence $U\le h+O(|Z-C|^2)$ near $C$. Lemma~\ref{lem:tangency} yields $U=F$ throughout the slit ellipse. Upper semicontinuity and $U\le F$ extend the equality to the slit.

Apply the same lemma at $P=B$ and $P=-B$ to the two strips, using $h=J$. The equality there follows from \eqref{eq:real-sat}, and the upper bound $F_a-J=w(|x|/C-R)^2$ vanishes to second order at the corresponding boundary point. Thus $U=J$ on each whole strip.

\subsection{Counting the contacts and atoms}

Inside the ellipse, by \eqref{eq:gradient-F}, the two one-sided $t$-derivatives on the slit are $\pm2\sqrt{1-x^2}$. Integrating the Laplacian by parts gives the jump of the derivative divided by $2\pi$, and the gradient stays bounded at the endpoints, so no endpoint masses occur. Therefore there
\[
 \mu=\frac{\Delta U}{2\pi}=\scdens(x)\dd x
\]
on the real slit, with zero mass elsewhere in the ellipse. The measure vanishes in the two strips because $J$ is harmonic. It also gives zero mass to the real intervals $C\le|x|\le B$. To see this, at each point $x$ in these intervals one has $U(x)=F_a(x)$ and $U\le F_a$ in a neighborhood. The submean difference over a circle of radius $r$ is therefore $O(r^2)$, uniformly over the intervals. Jensen's formula for the logarithmic potential gives $\mu(\overline{B(x,r/2)})=O(r^2)$, since each zero within that disk contributes at least $\log 2$ to the circle mean difference. This identity also follows from the local potential representation in Lemma~\ref{lem:compactness} by integrating the logarithm around the circle. Cover the intervals by $O(1/r)$ such disks and send $r\downarrow0$. Finally $U$ is finite at $\pm D$ by upper semicontinuity from the strips and the global upper bound. Hence there is no point mass at either endpoint of the scaled hull. We have proved
\begin{equation}\label{eq:real-riesz}
 \mu\big|_{[-D,D]}=\scdens(x)\dd x.
\end{equation}

Both the rescaled atom counting measure and the rescaled full real contact counting measure, each multiplied by $2/k$, are supported on $[-D-o(1),D+o(1)]$. Each contact has complex multiplicity at least two. In particular the contact measure dominates the atom measure, and $\mu_n$ dominates the contact measure. Along every extracted subsequence of Lemma~\ref{lem:compactness} these two real measures have further weakly convergent subsequences by the local mass bound. Each limit is supported on $[-D,D]$ and dominated by $\mu$, so by \eqref{eq:real-riesz} it has mass at most one. Equation \eqref{eq:lower-count} forces the mass of each to be at least one, after letting $\epsilon\downarrow0$. Both limits are therefore $\scdens(x)\dd x$. This argument applies to every subsequence, allowing arbitrary varying truths and arbitrary choices of maximizer. It proves the weak convergence in probability in Theorem~\ref{thm:main}, including its uniform and simultaneous assertions.

For the $L^p$ strengthening, put $M_X=\max_i|X_i|$. In the original input coordinate the entire function
\[
 \mathcal G(u)=\frac{H(eu)}{n\gamma(eu)}
\]
satisfies $|\mathcal G(u)|\le 1+e^{(\Im u)^2/2}$. Indeed the real kernel sum subtracted from one at $\Re u$ is between zero and one, and the modulus of each complex Gaussian differs from the real kernel by the factor $e^{(\Im u)^2/2}$. Also $\mathcal G(M_X+2)\ge1-e^{-2}$ by comparing kernels with their values at $M_X$. Jensen's formula on the disk of radius $4(M_X+2)$ centered at $M_X+2$ bounds the number of complex zeros in the half-radius disk by $O((1+M_X)^2)$. Every real contact lies in that smaller disk. Uniform Gaussian tails by \eqref{eq:ratio} imply bounded moments of all fixed orders for $M_X/\sqrt k$ (integrate the bound $n$ times the one-observation tail beyond a sufficiently large multiple of $\sqrt k$). Hence integrals of continuous tests of at most polynomial growth against either real measure have uniformly bounded moments of all fixed orders. Weak convergence on the hull event gives convergence in probability of the test integrals, and uniform integrability gives convergence in every finite $L^p$. This completes the proof of Theorem~\ref{thm:main}.

\section{Local spacings and atom weights}\label{sec:local}

We derive the conclusions from the moment test \eqref{eq:moment} and the converging normalized location measure \eqref{eq:semicircle}. The argument in this section is deterministic whenever these two inputs hold, which will allow its use in Section~\ref{sec:approx}.

\subsection{The almost-square Hermite evaluation matrix}

Set
\[
 \phi_j(z)=2^{-1/4}h_j(z/\sqrt2),\qquad
 V(z)=(\phi_0(z),\ldots,\phi_{N-1}(z))^{\mathsf T},
\]
where $N=\lfloor k/2-o(k)\rfloor$ is chosen with a positive subtracted amount sufficiently large to absorb the subexponential errors of the moment test. The $\phi_j$ are orthonormal in $L^2(\R,\dd z)$. With $z_i,\lambda_i$ as in Theorem~\ref{thm:local}, define the positive definite matrix
\[
 T=\int V(z)V(z)^{\mathsf T}\dd\nu_*(z).
\]
We have
\begin{equation}\label{eq:gram}
 \begin{gathered}
 \sum_i\frac{\lambda_i}{\gamma(z_i)}V(z_i)V(z_i)^{\mathsf T}=T+E,\\
 \norm{T}+\norm{T^{-1}}\le e^{o(k)},\qquad
 \norm{T^{-1/2}ET^{-1/2}}=o(1),
 \end{gathered}
\end{equation}
where matrix norms are operator norms. For the eigenvalue bounds, apply \eqref{eq:ratio} on a sufficiently large fixed multiple of the $\sqrt k$ interval. The real Hermite bound \eqref{eq:real-hermite} makes the weighted and unweighted Gram tails exponentially small in operator norm, by bounding the integral of the squared norm of $V$. Since the unweighted Gram matrix is the identity, the eigenvalue bounds follow. Each entry of $E$ is the difference of integrals of $\phi_j\phi_l$, which belongs to the span of $h_0,\ldots,h_{j+l}$ with polynomially bounded $L^2$ norm. By \eqref{eq:moment}, its absolute value is at most $\exp[-a(k-2N)+o(k)]$. Including the operator norm factor $N$ and $\norm{T^{-1}}$ leaves a bound of the same form for the relative error, uniform for $N\le k/2$. Choose $k-2N=o(k)$ tending to infinity sufficiently fast compared to the error in this exponent. This proves \eqref{eq:gram}. In the NPMLE setting with $W$ bounded between positive constants, the errors are logarithmic on the event \eqref{eq:net-bound}, so $N=\lfloor k/2-\sqrt k\rfloor$ suffices.

Form the $M$-by-$N$ matrix $A$ with rows
\[
 A_i=\sqrt{\lambda_i/\gamma(z_i)}\ V(z_i)^{\mathsf T}T^{-1/2}.
\]
By \eqref{eq:gram}, $A^{\mathsf T}A=I+o(1)$ in operator norm. Write $B_A=AA^{\mathsf T}$. Each diagonal of $B_A$ is at most $1+o(1)$, and $\tr B_A=N+o(k)$. As $M/N\to1$ by the support law, there exists a set of $M-o(k)$ good indices on which $(B_A)_{ii}=1+o(1)$ uniformly. In detail, let $\eta_k\downarrow0$ upper bound the operator error of $A^{\mathsf T}A$. The sum of the nonnegative differences $(1+\eta_k)-(B_A)_{ii}$ is $o(k)$. Discard the indices for which the difference exceeds a tolerance tending sufficiently slowly to zero. Between distinct good indices, $(B_A)_{ij}=o(1)$ uniformly by the $2$-by-$2$ principal minors of the positive semidefinite matrix $(1+\eta_k)I-B_A$.

\subsection{Local Hermite kernels}

Let $K_N(z,y)=V(z)^{\mathsf T}V(y)$ and $P_N(z)=\sqrt{N+1/2-z^2/4}$. We establish the bulk estimate
\begin{equation}\label{eq:sine-kernel}
 K_N\left(z,z+\frac{h}{P_N(z)}\right)
 =\frac{P_N(z)}{\pi}\left(\frac{\sin h}{h}+o(1)\right),
\end{equation}
uniformly on $|z|\le (1-\delta)2\sqrt N$ for each fixed $\delta>0$ and bounded $h$, with the quotient one at zero.

The generating function of the Hermite polynomials yields
\begin{equation}\label{eq:recurrences}
 \phi_N''=-P_N^2\phi_N,\qquad
 \phi_N'+\tfrac z2\phi_N=\sqrt N\,\phi_{N-1},\qquad
 z\phi_j=\sqrt{j+1}\,\phi_{j+1}+\sqrt j\,\phi_{j-1}.
\end{equation}
Writing $u=\phi_N$ and $P=P_N$, the energy $\mathcal D=u'^2/P+Pu^2$ satisfies
\[
 \mathcal D'=-(P'/P^2)(uu')'.
\]
On the stated bulk, $|uu'|\le\mathcal D/2$, $|P'/P^2|=O(N^{-1})$ and $|(P'/P^2)'|=O(N^{-3/2})$. Integration by parts from zero gives a bound for $|\mathcal D-\mathcal D(0)|$ by $O(N^{-1})$ times the supremum of $\mathcal D$ on the bulk interval. At zero
\[
 \phi_{2l}(0)^2=(2\pi)^{-1/2}\frac{(2l)!}{4^l(l!)^2},
\]
and the corresponding odd derivatives follow from \eqref{eq:recurrences}. Stirling's formula gives $\mathcal D(0)\to1/\pi$ for either parity. Absorbing the $O(N^{-1})$ term yields $\mathcal D(z)=1/\pi+o(1)$ uniformly in the bulk.

The recurrence in \eqref{eq:recurrences} telescopes to the Christoffel--Darboux identity, which, after using the lowering identity in \eqref{eq:recurrences}, takes the form
\begin{equation}\label{eq:CD}
 K_N(z,y)=\frac{u(z)u'(y)-u'(z)u(y)}{z-y}-\frac{u(z)u(y)}2.
\end{equation}
For fixed $z$ in the bulk, set $g(h)=\sqrt{P(z)}u(z+h/P(z))$. Then $g''+g=O(N^{-1})g$ uniformly for bounded $h$, and both initial data are bounded by the energy estimate. Variation of constants against sine and cosine gives errors $O(|h|/N)$ in the function and its derivative relative to the corresponding sine and cosine evolution. Their Wronskian reads
\[
 g(0)g'(h)-g'(0)g(h)=-\mathcal D(z)\sin h+O(|h|/N).
\]
Substitution into \eqref{eq:CD} yields \eqref{eq:sine-kernel}, including $h=0$ by continuity.

For the general density class, \eqref{eq:gram} and \eqref{eq:sine-kernel} imply that in this bulk
\[
 e^{-o(k)}\le V(z)^{\mathsf T}T^{-1}V(z)\le e^{o(k)}.
\]
For the good indices the identity $(B_A)_{ii}=(\lambda_i/\gamma(z_i))V(z_i)^{\mathsf T}T^{-1}V(z_i)=1+o(1)$ yields
\[
 \frac1k\log\lambda_i=-\frac{w}{v}x_i^2+o(1),
\]
using $\gamma(z)\propto e^{-wz^2/(2v)}$. The support law implies that the fraction of indices outside the bulk tends to zero as $\delta\downarrow0$, since $N\sim k/2$. Discarding the other $o(k)$ indices proves \eqref{eq:logweights}.

\subsection{Weight and spacing asymptotics with regular density ratio}

Now suppose $W$ is bounded and bounded away from zero, and uniformly continuous. Put $w_z=V(z)/\sqrt{K_N(z,z)}$. Uniformly on each fixed bulk interval,
\begin{equation}\label{eq:local-gram}
 \norm{(T-W(z)I)w_z}=o(1).
\end{equation}
Indeed Bessel's inequality bounds the squared norm by
\[
 \int |W(y)-W(z)|^2\frac{K_N(y,z)^2}{K_N(z,z)}\dd y.
\]
The kernel factor is a probability density in $y$ by orthonormality. Its integral over $|y-z|\le L/P_N(z)$ converges uniformly to $\pi^{-1}\int_{-L}^{L}(\sin h/h)^2\dd h$ by \eqref{eq:sine-kernel}. That integral tends to one as $L\to\infty$, by the Fourier isometry for an interval. On the neighborhood the difference of $W$ values tends uniformly to zero by uniform continuity, and outside it the difference is bounded. This proves \eqref{eq:local-gram}. Since $T^{-1}$ is bounded in operator norm by the reciprocal of the positive lower bound for $W$, we have
\[
 T^{-1}w_z=w_z/W(z)+o(1)
\]
uniformly in the bulk. The good diagonals of $B_A$ then give
\[
 \lambda_i=(1+o(1))\frac{\gamma(z_i) W(z_i)}{K_N(z_i,z_i)}
 =(1+o(1))\gamma(z_i)W(z_i)\frac{\pi\sqrt{2/k}}{\sqrt{1-x_i^2}},
\]
uniformly on good bulk indices by \eqref{eq:sine-kernel}. Exhausting the bulk proves \eqref{eq:weights} in the specified typical-index sense.

For any two distinct good indices in a fixed bulk interval, the normalized weighted kernel inner product tends uniformly to zero by the off-diagonal estimate for $B_A$. By \eqref{eq:local-gram}, this also holds for the unweighted inner product $w_{z_i}^{\mathsf T}w_{z_j}$. Equation \eqref{eq:sine-kernel} rules out $P_N(z_i)|z_j-z_i|\le\pi-\epsilon$ for any fixed $\epsilon>0$ and all sufficiently large $k$, since the sinc function has a strictly positive minimum for absolute arguments at most $\pi-\epsilon$. Here $K_N(z_j,z_j)/K_N(z_i,z_i)=1+o(1)$ whenever the scaled distance is bounded, by the uniform diagonal estimate and slow variation of $P_N$.

If two consecutive good bulk locations had $(k/2)(\scdf(x_{i+1})-\scdf(x_i))<1-\epsilon$, their gap in $z$ would be $O_\delta(k^{-1/2})$ by the positive bulk lower bound for $\scdens$. Taylor expansion would yield
\[
 P_N(z_i)|z_{i+1}-z_i|\le \pi(1-\epsilon)+o(1),
\]
which is impossible for large $k$. Every index discarded as bad affects at most two consecutive gaps. Therefore, exhausting the bulk, the fraction of consecutive normalized gaps below $1-\epsilon$ tends to zero for each $\epsilon>0$. Put $d_i=(k/2)(\scdf(x_{i+1})-\scdf(x_i))\ge0$. The mean of $(1-d_i)_+$ tends to zero. On the other hand $\sum_i d_i\le k/2$ by telescoping, and $M\sim k/2$, so
\[
 \frac1M\sum_i(d_i-1)_+
 =\frac1M\sum_i(1-d_i)_++\frac{\sum_i d_i-(M-1)}{M}\longrightarrow0.
\]
This proves \eqref{eq:spacing}. For the random estimator the moment and location inputs hold along the almost sure extracted subsequences used in the proof of Theorem~\ref{thm:main}. The preceding deterministic arguments yield the assertions in probability of Theorem~\ref{thm:local}, with the indicated uniformities.

\section{Deterministic stability at the optimal approximation exponent}\label{sec:approx}

\subsection{The exponent}

Lemma~\ref{lem:moment} applies to any finite approximant of squared Hellinger error at most $\exp(-2ak+o(k))$, for arbitrary $k\to\infty$. Lemma~\ref{lem:rank} then gives at least $(1-\epsilon)k/2$ locations for every fixed $\epsilon>0$ eventually. In particular if the exponent for $m$ locations improved on $4am$ by a fixed positive multiple of $m$, choosing $k=(2+\eta)m$ for some $\eta>0$ and choosing small enough $\epsilon$ would force more than $m$ locations. Thus $\liminf_m m^{-1}\log d_m(G_*)\ge-4a$.

For the upper bound, fix $\epsilon\in(0,1)$ and choose integer sample sizes with $\log n\sim4a(1-\epsilon)m$. Theorem~\ref{thm:main} and Lemma~\ref{lem:likelihood} imply that for all sufficiently large $m$ there exists a realization for which the fit has at most $m$ locations and squared Hellinger error at most $\exp(-4a(1-\epsilon)m+o(m))$. Hence $\limsup_m m^{-1}\log d_m(G_*)\le-4a(1-\epsilon)$. Letting $\epsilon\downarrow0$ proves \eqref{eq:approx}.

\subsection{A localized rank lower bound}

We prove a spatial lower bound for any deterministic sequence of finitely supported approximants satisfying \eqref{eq:moment} (with its transformed measure in place of $\widehat\nu$ and any real $k\to\infty$). Write $x_i=z_i/\sqrt{2k}$ for their scaled locations. For every fixed interval $I=(l,r)$ with closure in $(-1,1)$,
\begin{equation}\label{eq:local-rank}
 \liminf_{k\to\infty}\frac2k\#\{i:x_i\in I\}\ \ge\ \int_I\scdens(x)\dd x.
\end{equation}

Fix $\epsilon>0$ small, and let $N=\lfloor(1-\epsilon)k/2\rfloor$. In the $N$-dimensional space spanned by $\phi_0,\ldots,\phi_{N-1}$, in Lebesgue $L^2(\dd z)$, compress multiplication by $x=z/\sqrt{2k}$ to that space. The recurrence \eqref{eq:recurrences} gives a symmetric tridiagonal matrix whose only nonzero entries are the two adjacent diagonals $\sqrt{j/(2k)}$ for $1\le j<N$. The empirical eigenvalue probability converges to the semicircle of radius $\sqrt{1-\epsilon}$. Here is the moment computation. Row sums bound the spectrum uniformly. For a fixed even power $2h$, expand the diagonal entries as sums over returning paths of $2h$ adjacent unit steps. Except for $O(h)$ indices near the two matrix endpoints, there are $\binom{2h}{h}$ paths, each with weight $(j/(2k))^h+o(1)$ uniformly as the indices differ by at most $2h$. Averaging over $j$ gives the limiting moment
\[
 \frac1{h+1}\binom{2h}{h}\left(\frac{1-\epsilon}{4}\right)^h.
\]
Odd moments are zero. The even moments are those of the specified semicircle by integration. Polynomial approximation on the common bounded spectral interval gives the claimed weak convergence.

Let $d=(r-l)/2$, $b_I=(l+r)/2$, and choose $0<d'<d''<d$. Let $\mathcal V$ be the real subspace spanned by the eigenvectors with eigenvalues in $[b_I-d',b_I+d']$, intersected with the condition that the last Hermite coefficient is zero. The dimension loss from this condition is at most one. On $\mathcal V$ multiplication by $x$ agrees with its compression, with values in the full $N$-dimensional space. In particular each unit vector $f\in\mathcal V$ satisfies
\[
 \int (x-b_I)^2 f(z)^2\dd z\le (d')^2,
 \qquad
 \int_{|x-b_I|\le d''} f(z)^2\dd z\ge 1-(d'/d'')^2>0.
\]

Choose a sufficiently large fixed $A>2+|b_I|$. There is a polynomial $B(x)$ of degree at most $\epsilon k/8$ which is between zero and one on $[-A,A]$, at least $1/2$ on $|x-b_I|\le d''$, and at most $e^{-c_4k}$ on $[-A,A]\setminus I$ for fixed $c_4>0$. In fact take the probability of at most $L\theta$ successes in a binomial experiment with $L=\lfloor\epsilon k/16\rfloor$ trials and success probability $((x-b_I)/(2A))^2$, where $\theta$ is the midpoint of $(d''/(2A))^2$ and $(d/(2A))^2$. It is a polynomial in $x$ of degree at most $2L$. The required bounds follow from the exponential Markov inequality for binomial tails. The same expression, expanded as a polynomial outside $[-A,A]$, gives
\[
 |B(x)|\le [3(1+|x|/A)^2]^L.
\]
For each such $f$ set
\begin{equation}\label{eq:localized-test}
 \mathcal F(z)=[d^2-(x-b_I)^2]B(x)^2 f(z)^2,
 \qquad x=z/\sqrt{2k}.
\end{equation}
This function has polynomially bounded Lebesgue $L^2$ norm uniformly in unit vectors $f$. To see this, on $[-A,A]$ in $x$ use $|B|\le1$ and the polynomial supremum bound for $f$ by Cauchy--Schwarz and \eqref{eq:real-hermite}. Outside $[-A,A]$, \eqref{eq:real-hermite} applied to $\phi_j$ gives Gaussian decay of order $\exp(-c_5kx^2)$ up to polynomial factors for sufficiently large $A$, uniformly for $j<N$. This absorbs the growth bound for $B$ and, by \eqref{eq:ratio}, the weight $W$ as well. In particular the tails of the $L^2$ norm and of $\int|\mathcal F|\dd\nu_*$ outside this interval are exponentially small. Inside the interval the lower mass on $|x-b_I|\le d''$ and $B\ge1/2$ give a positive contribution at least $e^{-o(k)}$ to $\int \mathcal F\dd\nu_*$. The negative part occurs only outside $I$, costing at most $e^{-c_6k+o(k)}$ by the polynomial cutoff and the upper bound for $W$. Hence
\[
 \int\mathcal F\dd\nu_*\ge e^{-o(k)}.
\]
The expansion of $\mathcal F$ on the $h_j$ ends by degree $2N-2+4L+2\le(1-\epsilon/2)k$ for large $k$. The moment test \eqref{eq:moment} transfers strict positivity of its integral to the approximating measure, uniformly over such unit vectors, since the replacement error is at most $\exp(-a\epsilon k/2+o(k))$.

If there were fewer atoms in $I$ than $\dim\mathcal V$, a unit vector $f\in\mathcal V$ could be chosen vanishing at each of them. Then $\mathcal F\le0$ at every atom by \eqref{eq:localized-test}, contradicting the strict positivity. Thus the count in $I$ is at least $\dim\mathcal V$. The spectral convergence proved above bounds the limit inferior of the count multiplied by $2/k$ below by $1-\epsilon$ times the mass of $[b_I-d',b_I+d']$ for the radius-$\sqrt{1-\epsilon}$ semicircle. Let $d'\uparrow d$ and $\epsilon\downarrow0$ to obtain \eqref{eq:local-rank}.

\subsection{Stability and the channel consequence}

For a sequence satisfying \eqref{eq:rate}, set $k=2m$. The deterministic moment test holds. The lower bounds \eqref{eq:local-rank} for every bulk interval force weak convergence of the normalized locations to $\scdens(x)\dd x$ since the available total mass is at most one. More explicitly, a finite disjoint collection of bulk intervals can capture arbitrarily nearly all the semicircle mass. The lower bounds for these intervals imply tightness and total mass tending to one. For any subsequential weak limit and any open bulk interval, apply the closed-set upper bound for weak convergence to closed subintervals lying inside it, then exhaust the open interval by these subintervals using \eqref{eq:local-rank}. The limit dominates the semicircle and has total mass one, giving equality. In particular the number of actual distinct atoms is asymptotic to $m$.

The deterministic arguments of Section~\ref{sec:local} now apply directly to this moment and location input, with the general choice of $k-2N=o(k)$ dominating the moment error. They give the weight conclusion \eqref{eq:logweights}, and under the additional regularity assumptions give \eqref{eq:spacing} and \eqref{eq:weights}. This proves Theorem~\ref{thm:approx}.

Finally, for a finite-constellation distribution $G_m$ with second moment at most $s$, denote its observation output by $p_m$ in original coordinates and the density of $\N(0,v)$ by $p_v$. Expanding the Gaussian log density in the relative entropy yields
\begin{equation}\label{eq:capacity}
 \tfrac12\log(1+s)-I(G_m)=D(p_m\|p_v)+\frac{s-\int u^2\dd G_m(u)}{2v}.
\end{equation}
Indeed $I(G_m)$ is the output differential entropy minus that of the standard normal noise, and the second moment of the output is $1+\int u^2\dd G_m(u)$. The second term on the right is nonnegative and relative entropy dominates squared Hellinger distance by $-\log t\ge2(1-\sqrt t)$ for $t>0$. The capacity gap assumption of Corollary~\ref{cor:channel} therefore implies \eqref{eq:rate} for the Gaussian truth. The density ratio is $W=1$, giving the entire collection of deterministic spatial and weight conclusions.

\end{document}